\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.2in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,graphicx}
\usepackage[final]{microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,64,90}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={The integral algebra of motivic multiple zeta values}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\allowdisplaybreaks[2]
\title{\vspace{-2.7em}\bfseries\color{ink}The integral algebra of motivic multiple zeta values}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-2em}

\begin{abstract}
We determine the integral span of motivic multiple zeta values as a graded ring, using Hirose's confluence theorem for the comparison with motives. A single basis works at all primes. The factor generated rationally by the value of weight two has explicit denominators, and the remaining factors are free divided power algebras. We construct an integral torsor of associators, identify the graded dual of its acting Hopf algebra and compute the augmentation homology, associated graded ring and differential torsion. We describe the integral lattice in the rational algebra of single zetas and its subring of symmetric sums. The exact exponent of two dividing the motivic value of weight $2r+1$ and depth one is $2r-2-v_2(r)$. An index formula separates the determinant of the Hoffman cuts into the Hoffman index and integral Lie indices. In the Lie lattice quotients we exhibit classes of order $691^q$ and $3617^q$ for every positive integer $q$. At two, individual Hoffman values give divided power generators of the motivic ring. The normalization has zero conductor and equals the complete integral closure. A second application of complete integral closure strictly enlarges it and gives a completely integrally closed ring. For numerical values the basis assertion is conditional on Hoffman independence across weights.
\end{abstract}

\section{The integral question}
In weight four one already sees a difference between a rational basis and an integral one. Write $t=\zeta(2)$. The relations
\[
 \zeta(4)=\tfrac25t^2,\qquad \zeta(2,2)=\tfrac3{10}t^2
\]
give $t^2/10$ by subtraction. The Hoffman value $\zeta(2,2)$ spans a subgroup of index three in the lattice of this weight. As weight increases, both the primes occurring in the indices and the number of independent directions can change. We seek coordinates that account for multiplication as well as the additive lattice in every weight.

Brown determined a rational basis of the motivic algebra \cite{Brown}. Hirose, Maesaka, Seki and Watanabe gave an integral spanning set for numerical values using indices without ones \cite{HMSW}. Hirose's reduction \cite[Theorem 4]{Hirose} gives Hoffman generators over $\mathbb Z_{(2)}$. Our generators over $\mathbb Z$ may be integral \emph{combinations} of values. The choice is made once for all primes. A multiplication table then follows from binomial coefficients and one sequence of integers.

Put $v_p(p)=1$ and set
\begin{align}
 q_p(d)&=\lfloor d/(p-1)\rfloor,\qquad
 A_p(d)=q_p(d)+v_p(q_p(d)!),\nonumber\\
 D(d)&=\prod_p p^{A_p(d)},\qquad H_n=D(2n)/24^n. \label{denom}
\end{align}
Only finitely many factors differ from $1$. For homogeneous variables $X$ let $\Gamma_{\mathbb Z}(X)$ be the subring of $\mathbb Q[X]$ with basis the finite products of $\gamma_a(X_i)=X_i^a/a!$, one factor per variable. Define
\[
 T=\bigoplus_{n\ge0}\mathbb Z\,t^n/H_n\subset\mathbb Q[t],\qquad
 \prod_{m\ge3}(1-u^m)^{-g_m}=\frac{1-u^2}{1-u^2-u^3}.
\]
Indeed $A_p$ is superadditive by the floor inequality and integrality of binomial coefficients. Also $D(2)=24$, so $H_n$ is integral and $H_iH_j\mid H_{i+j}$.

\begin{theorem}\label{main}
Let $L^{\mathfrak m}$ be the $\mathbb Z$-span of the convergent motivic multiple zeta values, including $1$, in Brown's rational algebra. Using the confluence reduction of \cite{Hirose}, there are elements $z_{m,j}$ of weight $m$, for $m\ge3$ and $1\le j\le g_m$, such that multiplication induces
\[
  T\otimes_{\mathbb Z}\Gamma_{\mathbb Z}(z_{m,j})\ \simeq\ L^{\mathfrak m},
  \qquad t\longmapsto\zeta^{\mathfrak m}(2).
\]
The generators and the expansion of each basis element in values can be computed through any prescribed weight. In particular $L^{\mathfrak m}\cap\mathbb Q[t]=T$.
For the numerical span the same products always generate over $\mathbb Z$. They are a basis if and only if the numerical Hoffman values including $1$ are linearly independent over $\mathbb Q$ across all weights.
\end{theorem}
In the numerical assertion the independence hypothesis is precisely the part of the numerical Hoffman theorem in \cite{OAI} that is needed here. No transcendence result is used in the integral calculation. We isolate it first, then give the motivic and numerical comparisons.

Two examples illustrate the arithmetic of the basis. In the motivic lattice the largest positive integer dividing $\zeta(3)^a$ is $a!$, and the corresponding divisor of $\zeta(9)^a$ is $144^a a!$ (Theorem~\ref{th:ordcontent} and Proposition~\ref{prop:ordsmall}). The value with $a$ entries all equal to three is indivisible by any prime. The distinction comes from the projection onto one divided power factor. Theorem~\ref{th:ordstretch} gives a numerical statement independent of the basis hypothesis, namely that scaling every entry of an admissible index by $p^a$ puts its value in $p^a$ times the integral numerical span.

Theorem~\ref{univ} is the integral calculation. Theorem~\ref{torsor} identifies the Hopf algebra controlling the non-Tate directions. Section~\ref{homology} studies the augmentation, and Section~\ref{sec:ord} treats individual values, symmetric sums and the exact calculation through weight fifteen. The only use of Vandiver's conjecture is the indicated upper bound and its consequences in Corollary~\ref{cor:ordp}. Section~\ref{hoffman} computes the Hoffman indices through weight twelve and proves a propagation theorem for congruences between Lie brackets. Section~\ref{sec:norm} describes the normalization and the effect of iterating complete integral closure.

\subsection{Indices, generators and the scope of the results}

We use positive integral indices $\mathbf k=(k_1,\ldots,k_d)$ in
increasing summation order, so admissibility means $k_d\ge2$ if $d>0$.
Depth is $d$ and weight is $k_1+\cdots+k_d$. The numerical period is
\[
 \sum_{0<n_1<\cdots<n_d} n_1^{-k_1}\cdots n_d^{-k_d},
\]
with value $1$ on the empty index. A Hoffman index uses only the
entries two and three. The quotient of the full integral span by the
Hoffman span in a fixed motivic weight $N$ is a finite abelian group.
For example, in weight seven it is cyclic of order $453=3\cdot151$.
In weight nine it already needs three generators. A rational basis
or even a basis at the prime two cannot distinguish these two kinds
of discrepancy.

Three questions guide the arithmetic applications.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Which rational polynomials in the single zetas lie in the full
integral lattice? Theorem~\ref{th:ordcontent} answers this by a
coordinate test. The only odd-weight inputs are the positive generators
of the depth-one images of integral Lie lattices. Theorem~\ref{th:ordtwo}
gives their valuations at two and Proposition~\ref{prop:ordsmall}
computes the integers through weight fifteen.

\item How much of this lattice comes from sums over permutations?
Hoffman's symmetric sum formulas \cite[\S2]{HoffmanSym} explain the
rational reduction. When repeated entries occur we count distinct
orders. This convention retains more integral information. Section
\ref{symmring} determines the ring, its divided power closure, and
the images of its reductions, using the series for repetitions and
prime-local coordinates for symmetric functions.

\item Which indices arise when we use single Hoffman values in every
weight, and how are they related to integral Lie brackets?
Theorem~\ref{indexid} separates the two determinants. It also leads
to the explicit two-local system of individual Hoffman generators in
Theorem~\ref{LyndonHoffman}. Theorem~\ref{propagation} extracts
unbounded prime powers in the Lie lattice quotients from low-weight
congruences.
\end{enumerate}

To distinguish the inputs, the construction over varying associators
uses the local existence theorems of \cite{APS} and the torsor and
truncation results of \cite{Dri}. The weight ranks and motivic
comparison use \cite{Brown,Hirose,Furusho}. The Lie determinant
argument then works internally with the resulting lattices. The
geometric results on modules, the augmentation, the normal cone and
K\"ahler differentials depend only on the integral presentations.
In particular none of those steps requires a numerical period
injectivity assertion.

We use indices and divisibility in additive groups. An element of a free
abelian group is called primitive if it belongs to no prime multiple of
the group. This is separate from the Hopf algebra meaning of primitive,
where the coproduct of $a$ is $1\otimes a+a\otimes1$. In an integral
basis, divisibility is tested by a gcd of coordinates. A change of
basis used to test it must be unimodular over the ring in question.
The repeated use of saturated submodules below is what makes those
tests valid.

\section{The coefficient lattice}
Use the associator conventions of Drinfeld and of Alekseev, Podkopaeva and \v Severa \cite{Dri,APS}. For a series $B$ write $[w]B$ for a word coefficient in the noncommuting letters $x,y$. The parameter is $\mu$, the linear term is zero and $[xy]B=\mu^2/24$. We use the coordinate $t=-\mu^2/24$, allowing $t=0$. Functions of word coefficients are identified if they agree on all associators over characteristic-zero fields, after adjoining a square root for $\mu$ when necessary. In particular, this definition imposes the saturated relations when we pass to integral coefficients.

\subsection{Conventions and comparison of inputs}
For clarity, let $K$ be a field of characteristic zero. Give the completed
free associative algebra $K\langle\!\langle x,y\rangle\!\rangle$ its
coproduct for which $x$ and $y$ are primitive. An associator $B$ has
constant term one, is group-like and has no linear term. In the convention
of \cite[\S3.1, equations (11)--(13)]{APS} it satisfies, for $z=-x-y$,
\begin{align}
 B(y,x)B(x,y)&=1,\nonumber\\
 e^{\mu x/2}B(z,x)e^{\mu z/2}B(y,z)e^{\mu y/2}B(x,y)&=1,\label{fullhex}\\
 B(t_{12},t_{23}+t_{24})B(t_{13}+t_{23},t_{34})
 &=B(t_{23},t_{34})B(t_{12}+t_{13},t_{24}+t_{34})
       B(t_{12},t_{23}).\nonumber
\end{align}
The last equation is in the completed enveloping algebra of the
infinitesimal braid Lie algebra on four strands. The generators satisfy
$t_{ij}=t_{ji}$, $[t_{ij},t_{ik}+t_{jk}]=0$ and $[t_{ij},t_{kl}]=0$
for pairwise distinct indices in each relation. All these identities
can be tested in finite degree by rational linear algebra. In the
pentagon, for example, form the space of words in the six generators
in each degree and quotient by the span of left and right multiples
of the defining associative relations of that degree.

The two signs of the parameter give the same family. Indeed invert the
hexagon, apply duality and permute the variables, using cyclic rotation
of a product equal to one. The linearized equations at parameter zero
give the homogeneous pieces of $\mathfrak g$. The group-like identity
linearizes to the primitive condition. The other equations become
antisymmetry, the three-cycle relation and the additive pentagon.
These descriptions agree with the stable derivation normalization
in \cite[\S2.2]{FurSDA}. In this paper the group law is fixed by
the action, so that any passage from a right action to a left action
must also reverse the order in the convolution pairing.

There are three integral objects one might associate to these equations.
The first is a quotient of a word module by specified integral relations.
The second is the lattice of word functions on characteristic-zero
solutions. The third is the coordinate ring obtained by reducing a
chosen presentation of equations at a prime. We compute the second
object and its base changes. A quotient by specified relations maps
onto it as soon as the relations hold on all the solutions. Such a map
can have torsion kernel even if it is a rational isomorphism. Likewise,
reducing equations with denominators cleared can add solutions in
positive characteristic. No equality with such a functor of solutions
is needed here.

The relevant comparison on the motivic side has a precise scope.
Hirose and Sato established confluence relations for numerical values
\cite{HS}. Furusho's theorem \cite[Theorem 1]{Furusho} identifies
their vanishing on a commutator group-like series with the pentagon.
Hirose \cite[Theorem 4 and \S1.2]{Hirose} reduces the confluence
quotient to the Hoffman family over $\mathbb Z_{(2)}$ and explains
the motivic consequence. Seki \cite[Theorem 1.3]{Seki} gives a
finite-sum treatment of the corresponding numerical spanning theorem.
For the integral motivic comparison it is the reduction in the
\emph{confluence quotient} that we use. A numerical spanning identity
alone would not supply a relation on varying associators.

Write $G=\mathrm{GRT}_1$ and $\mathfrak g=\mathfrak{grt}_1$ with their degree filtrations. We use the operators
\[
 T_g B=B(gxg^{-1},y)g .
\]
Here the inverse inside the substitution is ordinary series inversion. Take the product on $G$ for which $T_gT_h=T_{g*h}$, so $g*h=T_gh$. This specifies the order of the Lie bracket as well. The action is simply transitive at parameter one \cite[\S3]{APS}. Scaling gives the same assertion at nonzero parameter, since scaling is an automorphism of the graded group. At zero it is the group acting on itself.

Let $L$ be the integral span of all word functions on this family. Its admissible functions will be denoted by
\begin{equation}\label{word}
 \zeta(k_1,\ldots,k_d)=(-1)^d
 [x^{k_d-1}y\cdots x^{k_1-1}y]B,\qquad k_d\ge2 .
\end{equation}
This is the increasing summation convention at the Knizhnik--Zamolodchikov point, which has $\mu=2\pi i$. The reversed order matters when comparing with words read along a path. Until a specialization is stated, $\zeta$ denotes a function.

\begin{lemma}\label{shuffle}
The unit and the admissible functions span $L$. This is a ring graded by weight and its positive part is closed under $f\mapsto f^a/a!$ for every $a\ge1$.
\end{lemma}
\begin{proof}
Group-likeness gives shuffle multiplication. Scaling separates degrees. Single-letter functions vanish, hence so do pure powers of a letter. If $v$ starts in $x$, the shuffle of $y^b$ and $v$, for $b>0$, contains $y^bv$ once, with all other terms having fewer initial $y$'s. Its value is zero. After this induction shuffle away trailing $x$'s by the same argument, which preserves an initial $x$. All coefficients stay integral. For a nonempty word the labelled interleavings of $a$ copies admit a free action permuting the labels while preserving the output word. Each coefficient is thus divisible by $a!$. The multinomial expansion proves the result for sums.
\end{proof}

\subsection{A compatible even section}

Write $A_p$ as in \eqref{denom}. These are the sharper exponents
$a_p$ of \cite[Proposition 3.3]{APS}. Their distinction from the
exponents $b_p$ used in the natural associator theorem matters
integrally. For example at two and degree six, $A_2(6)=10$,
whereas $\lfloor 2\cdot 6-1\rfloor=11$. We give the lifting argument
because membership in the exact lattice is needed in every degree.

\begin{lemma}\label{section}
There is a computable even rational parameter-one associator $\Phi_0$
whose degree $d$ coefficients lie in $D(d)^{-1}\mathbb Z$. Every
rational associator truncation with these bounds extends with the
same bounds. If its odd components vanish, the extension can be chosen
even.
\end{lemma}
\begin{proof}
Call a rational series bounded if it satisfies these conditions on its
coefficients, and call a series over $\mathbb Q_p$ bounded if it
satisfies the single condition $v_p\ge -A_p(d)$ in degree $d$.
Superadditivity gives stability under multiplication, under series
inversion at constant term one, and under the substitutions in $T_g$.
For instance each term contributing to an output word in the substitution
is an integer multiple of a product of coefficients whose weights sum to
the output weight.

\smallskip
\emph{Homogeneous corrections.}
For homogeneous $\psi\in\mathfrak g_m$, suppose $\psi$ satisfies the
degree $m$ bound. Set $D_\psi x=[\psi,x]$, $D_\psi y=0$ and
extend as a derivation. Differentiating the action gives
\[
 \exp_G(s\psi)=\sum_{a\ge0}\frac{s^a}{a!}U_a,\qquad
 U_0=1,\qquad U_{a+1}=D_\psi U_a+U_a\psi
\]
as in \cite[proof of Proposition 4.1]{APS}. The $U_a$ have degree
$am$ and their coefficients are integral polynomials homogeneous
of degree $a$ in the coefficients of $\psi$. The bound follows from
\begin{equation}\label{correst}
 A_p(am)\ge a A_p(m)+v_p(a!).
\end{equation}
For $q=q_p(m)>0$ use $q_p(am)\ge aq$ and the integral number
$(aq)!/((q!)^a a!)$ of partitions into unlabelled blocks of size $q$.
For $q=0$ use $v_p(a!)\le\lfloor a/(p-1)\rfloor\le q_p(am)$.
This also proves the assertion over a single local field.

If two parameter-one associators agree below $m$, their difference
in degree $m$ lies in $\mathfrak g_m$. To see this, transport one to
the other by simple transitivity \cite[\S3.1]{APS}. The lowest
nonconstant homogeneous part of the transporting element acts by
addition in its degree. Hence it is zero below $m$, and its component
in degree $m$ agrees with that of its group logarithm. Equivalently
one can subtract the defining equations in that degree. For
truncations one may first extend without bounds by
\cite[Proposition 5.8]{Dri}. Thus at any stage a bounded choice of
the difference can be realized by a bounded exponential which leaves
every smaller degree unchanged.

\smallskip
\emph{Parity and local existence.}
Theorem 2.1 and Theorem 3.4 of \cite{APS} provide a bounded point
over $\mathbb Q_p$ for each $p$. In the latter result one takes the
cyclotomic multiplier to generate a dense subgroup at odd $p$ and
to lie in $5+8\mathbb Z_2$ at two. These statements use the sharper
bound even at two. If the smaller odd degrees vanish, compare a point
$B$ with $B(-x,-y)$ in its next odd degree $m$. The difference there
is twice its degree $m$ component up to sign. It follows over the
field that $B_m$ itself lies in the Lie space. It already has the
coefficient bound, so $\exp_G(-B_m)$ kills it with no loss of
integrality at two. Iterating gives a bounded even local point.
Similarly one obtains an unrestricted rational even point starting
from a rational associator \cite{Dri} and ignoring the bounds.

\smallskip
\emph{Rational construction.}
We include the descent from local existence, so the argument does
not need a surjectivity assertion for the sharper truncation maps
in \cite[Remark 4.2]{APS}. Suppose a rational even point $B$ already
has the bounds below an even $m\ge4$. At any prime $p$ start from
a bounded even local point and match the degrees of $B$ below $m$.
Each required correction has the bound and is in even degree. The
corrected local point $B^{(p)}$ supplies a difference
$\psi_p=B^{(p)}_m-B_m$ in the local Lie space. We need only do this
at the finitely many primes where $B_m$ is outside the bound. At all
other primes put $\psi_p=0$.

The lattice $\mathfrak g_m(\mathbb Q)\cap\mathbb Z\langle x,y\rangle_m$
is saturated in the finite free word module. A basis extends to an
integral basis of the latter, and its $\mathbb Z_p$-span is precisely
the local integral Lie lattice, by the rational defining linear equations.
In this basis choose a rational $\psi$ such that
\[
 D(m)(\psi-\psi_p)\text{ is integral at every }p.
\]
For each coordinate of $D(m)\psi$ simply sum the finite negative-power
parts of the corresponding $p$-adic expansions of $D(m)\psi_p$.
Every other summand is integral at the prime under consideration.
Now $\exp_G(\psi)$ acting on $B$ gives the bound through $m$.
It preserves parity, and the process stabilizes coefficientwise.
The initial degree two is fixed by the parameter.

Finally, from the resulting bounded rational point one matches any
given bounded truncation degree by degree using the homogeneous
corrections already proved. This time each correction is bounded at
all primes because both inputs are. Parity is preserved for an even
truncation. In any prescribed degree it is therefore enough to
enumerate numerators over $D(m)$ in finite boxes of increasing size,
testing the rational truncation equations and imposing parity.
Starting with a compatible prefix, the next search always terminates.
This gives a computable compatible section without a need to compute
the initial local points.
\end{proof}

\subsection{The exact Tate divisors}

\begin{lemma}\label{evens}
For every parameter the universal single zetas of even weight satisfy
\[
 \zeta(2j)=-\frac{B_{2j}(-24t)^j}{2(2j)!}
\]
where $u/(e^u-1)=\sum_{j\ge0} B_j u^j/j!$.
\end{lemma}
\begin{proof}
We keep the full hexagon in this calculation. Its linearization
alone would leave a term from $B(z,x)$ in even weight.
First set $\mu=1$ and substitute
$x=\operatorname{diag}(u,0)$, $y=E_{12}$, $z=-x-y$.
This substitution is well defined in each coefficient of $u$
since terms with two strictly upper triangular factors vanish.
Write $B(x,y)=1+f(u)y$ and $B(z,x)=1+g(u)y$.
On upper triangular inputs the commutator ideal is abelian. Hence
the Lie series $\log B(X,Y)$ evaluates to
$h(\operatorname{ad}X,\operatorname{ad}Y)[X,Y]$. Indeed a
nonvanishing Lie word is obtained by successive adjoint actions on
a simple commutator, and the actions commute there. Antisymmetry
allows $h$ to be symmetrized. The evaluated logarithm squares to zero.
Thus
\[
 f(u)=u h(u,0),\qquad g(u)=u h(-u,u),\qquad
 B(y,z)=1-f(-u)y.
\]
The series $g(u)$ is odd. Taking the upper right entry of
\eqref{fullhex} gives
\[
 e^{u/2}g(u)-\frac{e^{u/2}-1}{u}-f(-u)+\frac12+f(u)=0.
\]
Add the equation at $-u$ and solve for $g$, obtaining
$g(u)=1/u-1/(2\sinh(u/2))$. Substituting back yields
$f(u)-f(-u)=\tfrac12\coth(u/2)-1/u$. As the only words contributing
to $f$ are $x^a y$, comparison of coefficients and rescaling give
the formula for nonzero parameter. For the zero fibre every $g\in G$
is the specialization at $\lambda=0$ of
$T_g\Phi_0(\lambda x,\lambda y)$. These word coefficients are
polynomial in $\lambda$ degree by degree, so the identity remains true.
Compare the depth-one calculation of \cite[\S4]{FurSDA}.
\end{proof}

\begin{lemma}\label{tate}
The functions $t^n/H_n$ all belong to $L$.
\end{lemma}
\begin{proof}
For $p=2,3$ one has $v_p(H_n)=v_p(n!)$. At two this uses
$v_2((2n)!)=n+v_2(n!)$, and at three $q_3(2n)=n$.
For $p\ge5$ put $h=(p-1)/2$ and write $n=kh+b$, $0\le b<h$.
Then $v_p(H_n)=k+v_p(k!)$, while the coefficient of $t^h$ in
$\zeta(p-1)$ has valuation $-1$ by Lemma~\ref{evens}.
For the last assertion it suffices to invert the series
$(e^u-1)/u$ through degree $p-1$. All coefficients below that
degree are $p$-integral and the coefficient of degree $p-1$ has
valuation $-1$. Its inverse has the same property.

The elements
\[
 t^n/n!,\qquad \gamma_k(\zeta(p-1))\,t^{b}
\]
belong to $L$ by Lemma~\ref{shuffle}. The first attains the
required denominator at $2,3$ and the second at the indicated large
prime. Together with $t^n$ they generate a subgroup containing
$t^n/H_n$ by B\'ezout. Indeed an additive subgroup of $\mathbb Q$
generated by $1$ and finitely many rationals contains the reciprocal
of the least common multiple of their reduced denominators.
Only the primes $p\le2n+1$ are needed.
\end{proof}

\section{Integral coordinates and comparison}
Choose a basis $e_{m,j}$ in each saturated word lattice
\[
 \Lambda_m=\mathfrak g_m(\mathbb Q)\cap\mathbb Z\langle x,y\rangle_m,\qquad
 r_m=\operatorname{rank}\Lambda_m,\qquad \Lambda=\bigoplus_{m\ge3}\Lambda_m.
\]
The bracket on $\Lambda$ is integral by differentiation of the substitution formula. Order the pairs $i=(m,j)$ by increasing weight $m_i=m$, breaking ties once and for all. Write $Z_i$ for variables of those weights. Put
\[
 P(Z)=\prod_i^{*}\exp_G(Z_i e_i),\quad
 C(t)=\Phi_0(\mu x,\mu y),\quad F(t,Z)=T_{P(Z)}C(t),\quad \mu^2=-24t .
\]
The product is taken from left to right in the specified group order. Each coefficient is a weighted homogeneous polynomial over $\mathbb Q$, since $C$ is even and each truncation uses finitely many factors. This is a parametrization without repetitions. Given the parameter, the difference between a target and the approximation matching through weight $m-1$ lies in $\mathfrak g_m$, by simple transitivity. Inserting the degree $m$ factors adds just $\sum_j Z_{m,j}e_{m,j}$ there. Thus the parameters exist and are unique by recursion. Parameter zero gives $P(Z)$ itself.

\begin{theorem}\label{univ}
In these coordinates the full integral coefficient lattice and the group coefficient lattice $B_G$ are
\[
 L=T\otimes_{\mathbb Z}\Gamma_{\mathbb Z}(Z_i),\qquad
 B_G=\Gamma_{\mathbb Z}(Z_i).
\]
Their intrinsic definitions as rings of functions are independent of the chosen section, order and integral bases. All changes between such coordinates preserve the indicated integral lattices.
\end{theorem}
\begin{proof}
The section contributes to degree $2n$ a multiple of $t^n/H_n$ by Lemma~\ref{section}. In an individual exponential the coefficient of $Z_i^a/a!$ is integral in the word basis by the differential recursion. Multiplication, substitution and inversion at constant term one preserve these inclusions, proving the upper bound on $L$.

For the reverse inclusion start with Lemma~\ref{tate}. Suppose the divided powers for weights below $m$ are available. Subtract from $F_m$ its value with all variables of weight at least $m$ set to zero. By the upper bound on that smaller family and the induction hypothesis the subtracted coefficients belong to $L$. The difference is $\sum_j Z_{m,j}e_{m,j}$. A saturated submodule of a finite free abelian group is a direct summand, so integral word functionals recover each $Z_{m,j}$. Lemma~\ref{shuffle} recovers its divided powers. Specialization at $t=0$ gives the second equality. Both left sides have intrinsic definitions, proving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Rationally the universal coefficient space maps onto the motivic one. Indeed the motivic associator satisfies the pentagon \cite[\S25.9]{Andre}, as used in \cite[\S1.2]{Hirose}. One may work over the fraction field of Brown's algebra, a domain by its shuffle polynomial description \cite{Brown}, and adjoin the parameter. The motivic coefficients specialize the universal ones with convention \eqref{word}. Conversely every universal point annihilates confluence relations by Furusho's theorem \cite{Furusho}, with the word reversal in its pairing. Hirose's Theorem 4 therefore bounds the dimension in each weight by the number of Hoffman words there. By Brown's motivic basis theorem the quotient already has that dimension. The map is an isomorphism over $\mathbb Q$, and it carries the integral span onto precisely $L^{\mathfrak m}$ by the definition of both lattices. This does not require an assertion about torsion in the raw confluence quotient over $\mathbb Z$.

The Hoffman series is $1/(1-u^2-u^3)$ by concatenating letters. Removing the $T$ factor shows $r_m=g_m$, since the exponents of the Euler product are determined successively. Integral kernels and extracting functionals are computed by Smith reduction on the homogeneous Lie equations with denominators cleared. The constructions in Lemmas~\ref{section} and \ref{tate} and the induction of Theorem~\ref{univ} now give integral combinations in either direction. Finally periods give a surjection of integral spans. Its kernel vanishes precisely when it vanishes after tensoring with $\mathbb Q$, since the source is torsion-free. In the rational Hoffman basis this is exactly the stated independence.
\end{proof}

\subsection{Relations and numerical specialization}

The preceding proof also gives integral information about the
confluence quotient. Let $\mathcal A_N$ be the free abelian group on
admissible words of weight $N$ in the sign convention of
\cite[(1.1)]{Hirose}, and let $C_N$ be its quotient by the integral
confluence relations of \cite{HS,Hirose}. Include the empty word in
weight zero.
\begin{corollary}
The kernel of $C_N\to L_N$ is its torsion subgroup. This subgroup
has odd order. Consequently for every prime $p$ the $p$-primary
part of that kernel measures exactly the excess of the integral
confluence quotient over the word lattice after localization at $p$.
\end{corollary}
\begin{proof}
The map is surjective by Lemma~\ref{shuffle}, and its rationalization
is an isomorphism by the dimension argument above. The target is
torsion-free. After localization at two the source is generated by
the Hoffman classes by \cite[Theorem 4]{Hirose}, and their images
are linearly independent over the rationals. Hence the localized
kernel is zero. The source is finitely generated in this weight.
\end{proof}

For numerical applications write $L^{\rm num}$ for the integral
span in $\mathbb R$ and $\pi_{\rm per}:L\to L^{\rm num}$ for the
period map after the motivic identification. For a positive integer
$d$ one has the exact test
\[
 \pi_{\rm per}(f)\in d L^{\rm num}
  \quad\Longleftrightarrow\quad f\in d L+\ker\pi_{\rm per}.
\]
In particular every divisibility proved inside $L$ survives
specialization. Primitivity requires more care because the quotient
by the period kernel can introduce additional divisibility.
The same issue occurs for an assertion that a numerical element
belongs to the rational span of a specified family.

For a divisibility test confined to a fixed weight one can weaken
the independence hypothesis. If the numerical Hoffman periods of
weight $N$ are independent, the map on $L_N$ is injective by
\cite[Theorem 1.1]{Brown} and rational reduction. Every lattice
index and every content computed in $L_N$ then holds in
$\pi_{\rm per}(L_N)$, independently of other weights.
Under this within-weight independence hypothesis, one obtains the same
divisibility upper bounds in the unrestricted integral numerical
ring if the rational span
of periods of weight $N$ meets the sum of the other weight spaces
in zero. Indeed an equality with a finite sum of terms of different
weights can then be projected to its weight $N$ part.
These observations explain the use of across-weight independence
in Theorem~\ref{main}.

\section{Integral descent and the graded dual}
There is a distinction between taking the fibre at zero over the integral base and simply killing the element $t$. We make it explicit, along with the action on that fibre.

\begin{theorem}\label{torsor}
The ring $B_G$ is a graded Hopf algebra over $\mathbb Z$. The action makes $\operatorname{Spec}L$ a trivial torsor over $\operatorname{Spec}T$ for $\operatorname{Spec}B_G$. Its coinvariant ring after any base change $T\to R$ is $R$. Write $U_{\mathbb Z}(\Lambda)$ for the ordinary enveloping algebra with the weight grading. There is a canonical graded Hopf isomorphism
\[
 U_{\mathbb Z}(\Lambda)\ \xrightarrow{\ \sim\ }\ 
 B_G^\vee=\bigoplus_{d\ge0}\operatorname{Hom}_{\mathbb Z}((B_G)_d,\mathbb Z).
\]
For every commutative ring $R$, ideals of $R\otimes_T L$ stable under all infinitesimal actions of $\Lambda$ are precisely the extensions of ideals of $R$.
\end{theorem}
\begin{proof}
The product on $G$ is integral in word coefficients. The group inverse is computed recursively, because each new degree of a product is the sum of the two components plus an integral expression in smaller degrees. These formulas restrict the rational Hopf operations to $B_G$ and the action to a coaction on $L$. All tensor identities descend from characteristic zero by freeness in each weight. The section $C(t)$ identifies the action with left translation on the second factor of $T\otimes B_G$ by Theorem~\ref{univ}. The torsor identity follows from the inverse to $(g,h)\mapsto(g*h,h)$. Its base changes remain faithfully flat since the coefficient basis includes $1$. Applying the counit to the second leg of the invariance equation gives the coinvariant assertion.

Differentiate a function at $\exp_G(s e)$ at $s=0$ for $e\in\Lambda_m$. This is integral on word functions and primitive in the dual. The convolution commutator is the Lie bracket, as seen by taking the mixed coefficient in the group commutator. It induces the displayed morphism. For an ordered monomial $\prod e_i^{a_i}$, evaluate its functional by differentiating along the ordered product $P(Z)$. Repeated applications in one direction sum the corresponding parameters because that factor is a one-parameter group. Thus its value on $\prod\gamma_{b_i}(Z_i)$ is exactly $\prod_i\delta_{a_i b_i}$. These monomials span by reordering with the bracket relations, and the pairing shows they are a basis. No rational change of lattice enters the duality.

After base change, stability under the infinitesimal actions implies stability under all compositions, in whichever order the coaction requires. By the duality just proved, every coefficient of the coaction of an element of a stable ideal $J$ belongs to $J$. Identify the algebra with $R\otimes B_G$, and take $f\in J$ with top weight $d$ in the $B_G$ factor. The bidegree $(d,0)$ of its coaction is $f_d\otimes 1$. Extracting the first-leg coefficients of weight $d$ therefore puts each coefficient of $f_d$ in $J\cap R$. Subtract and descend. This proves $J=(J\cap R)(R\otimes_T L)$, and the converse follows by linearity over the base.
\end{proof}

In particular the group fibre over the augmentation is $L/T_+L$, where $T_+$ is the positive part. This ideal is the saturation of $tL$, since it is so rationally and the quotient is torsion-free. On the other hand, as a graded abelian group,
\[
 L/tL\simeq B_G\ \oplus\
 \bigoplus_{n\ge1}\left(B_G/(H_n/H_{n-1})B_G\right)[2n],
\]
where brackets raise weights. This follows by multiplying the indicated Tate basis by $t$. For instance the class of $t^2/10$ has exact order ten in $L/tL$.

\subsection{All residue characteristics}
Put $R=\mathbb Z_{(p)}$. For $p=2,3$, $T_R=\Gamma_R(t)$ by the valuation formula in Lemma~\ref{tate}. For $p\ge5$ define $h=(p-1)/2$ and $w=t^h/p$. Then
\[
 T_R\simeq\Gamma_R(w)[t]/(t^h-pw).
\]
Indeed the relation is monic and the basis $t^r\gamma_k(w)$, $0\le r<h$, has denominator $p^k k!$ in degree $2(kh+r)$, exact up to a unit. In either case a divided power factor on a variable $v$ becomes
\[
 \Gamma_{\mathbb F_p}(v)=
 \bigotimes_{a\ge0}\mathbb F_p[Y_a]/(Y_a^p),\qquad
 Y_a=\gamma_{p^a}(v)\bmod p .
\]
For the base-$p$ digits of $n$, the associated digit monomial equals a unit times $\gamma_n(v)$ by Legendre's formula, whereas the $p$th power of a digit has a coefficient divisible by $p$. Apply this to the $Z_i$ and to $t$ or $w$, respectively. There is one extra factor $\mathbb F_p[t]/(t^h)$ at $p\ge5$. In particular $t$ has exact nilpotence index $h$ at each $p\ge5$. Its square vanishes modulo five.

\begin{corollary}
Over $\mathbb F_p$ the primitive elements of $B_G^\vee\otimes\mathbb F_p$ have basis $e_i^{p^a}$ for $a\ge0$. Under the action of Theorem~\ref{torsor}, after base change to any field at any point of $\operatorname{Spec}T$, the fibre has no nonzero proper ideal stable under every $e_i$.
\end{corollary}
\begin{proof}
Primitives are dual to the indecomposables of the augmentation ideal. The digit presentation gives the basis of indecomposables, and the ordered pairing gives exactly the powers displayed. The last assertion is the ideal statement over a field.
\end{proof}

\subsection{Descent for modules with a compatible Lie action}
The integral duality has a module consequence. We give the argument to
make explicit the difference between the ordinary infinitesimal action
and a choice of extra operators in characteristic $p$.

Use the section to identify the torsor with the group, and take right
translations on the group. Inversion carries these to left translations,
with inverse group argument. Let $R$ be an arbitrary commutative ring in
degree zero, put $B=R\otimes B_G$, and write
$U=R\otimes U_{\mathbb Z}(\Lambda)$ and
$\mathfrak l=R\otimes\Lambda$. For $f\in B$ use the pairing of
Theorem~\ref{torsor} to write $f(v)$ for its value on $v\in U$.
Our left action on functions is
\begin{equation}\label{rightreg}
 (u f)(v)=f(vu).
\end{equation}
An element $e\in\mathfrak l_d$ thus acts by a derivation lowering
weight by $d$. The ring $B$ has the weight grading from the group
factor alone. This makes sense even after a nonhomogeneous
specialization of $T$.

\begin{theorem}\label{moduledesc}
Let $M$ be a graded $B$-module bounded below in weight, endowed with a
left $\mathfrak l$-action in which degree $d$ lowers weight by $d$.
Suppose the action satisfies
\[
 e(fm)=(e f)m+f(e m),\qquad e\in\mathfrak l,\quad f\in B,\quad m\in M.
\]
Put $N=M^{\mathfrak l}$. Multiplication gives an isomorphism of graded
$B$-modules with Lie action
\[
 B\otimes_R N\ \xrightarrow{\ \sim\ }\ M.
\]
Taking invariants is exact on such modules and commutes with arbitrary
extension of $R$. Moreover the finite-weight Lie cohomology of $M$
is $N$ in degree zero and vanishes in positive cohomological degrees.
\end{theorem}

Here a cochain of total weight $n$ on $\bigwedge^q\mathfrak l$ sends
input of weight $s$ to $M_{n-s}$, and the complex is the direct sum
over $n$. The boundedness hypothesis ensures that only finitely many
input degrees can occur at fixed $n$. These assertions do not require
$M$ to be free, or $R$ to contain the rationals.

\begin{proof}
The proof uses the Hopf module argument of \cite[Theorem 4.1.1]{Sweedler};
we spell out the step integrating the Lie action. Let $u_i,b_i$ be
dual homogeneous bases of $U,B$. The action extends to $U$ by the
universal property. Define
\[
 \rho(m)=\sum_i (u_i m)\otimes b_i \in M\otimes_R B .
\]
The sum is finite by the lower bound. Evaluating on $u,v$ in the two
$B$-legs of $(\rho\otimes1)\rho(m)$ gives $u(vm)=(uv)m$, proving
coassociativity. Evaluation at $1$ gives the counit identity.
The Leibniz rule extends from primitive generators to the coproduct
formula for every $u\in U$, by multiplicativity. Therefore
$\rho(fm)=\Delta(f)\rho(m)$, using \eqref{rightreg}.
The condition $\rho(n)=n\otimes1$ is equivalent to
$\mathfrak l n=0$, since the positive part of $U$ is generated by
$\mathfrak l$.

Write $\rho(m)=\sum m_{(0)}\otimes m_{(1)}$ and let $\sigma$ be the
antipode of $B$. Define
\[
 P(m)=\sum \sigma(m_{(1)})m_{(0)}.
\]
Compatibility and the antipode identities give $P(fm)=\epsilon(f)P(m)$
and $\rho(P(m))=P(m)\otimes1$. For the latter identity, the expanded
expression is
$\sum \sigma(m_{(3)})m_{(0)}\otimes
m_{(1)}\sigma(m_{(2)})$, which contracts to the assertion.
The inverse to multiplication is
\[
  m\longmapsto\sum m_{(1)}\otimes P(m_{(0)}).
\]
Indeed multiplication contracts the two adjacent legs via the antipode,
and the composite starting at $f\otimes n$ reduces to
$\sum f_{(2)}\otimes\epsilon(f_{(1)})n=f\otimes n$.
Thus $N$ is also the quotient $M/B_+M$. The projection $P$ is natural
and fixes invariants, so invariants lift along surjections. The explicit
isomorphism proves compatibility with scalar extension.

For cohomology, use the Chevalley--Eilenberg resolution
$U\otimes_R\bigwedge^\bullet\mathfrak l$ of $R$
\cite[Chapter XIII]{CartanEilenberg}. In the present setting its
exactness follows by filtering by enveloping length plus exterior
degree. The ordered basis of Theorem~\ref{torsor} gives the associated
graded symmetric algebra. The associated graded resolution is the
Koszul complex for polynomial variables, exact in positive degrees
by tensoring the one-variable resolutions. Each weight has finite
filtration, so exactness lifts. Moreover at each weight this augmented
resolution is split exact over $R$, since it is bounded and consists
of free modules with projective augmentation.

Under $M=B\otimes N$, cochains of total weight $n$ identify with
\[
 \bigoplus_{s\geq0}
 \operatorname{Hom}_R\!\left(
       (U\otimes_R\textstyle\bigwedge^\bullet\mathfrak l)_s,
       N_{n-s}\right).
\]
The identification evaluates the $B$ coordinate on the $U$ input.
Equation~\eqref{rightreg} identifies the differentials, including the
order of multiplication in the action terms. The splitting proves
the claimed cohomology.
\end{proof}

\begin{corollary}\label{equivops}
All $R$-linear operators on $B$ commuting with the infinitesimal actions
in \eqref{rightreg} form the opposite algebra of the completed enveloping
algebra $\prod_{d\geq0}U_d$. Such an operator is a derivation precisely
when the corresponding element is primitive. It is a unital algebra
homomorphism precisely when that element is group-like.
\end{corollary}
\begin{proof}
For an equivariant operator $A$, the functional $f\mapsto (Af)(1)$
is an element $\alpha$ of the completed dual of $B$, which is the
given product. Then
\[
 (Af)(v)=(A(v f))(1)=f(\alpha v).
\]
Conversely this gives an operator for every $\alpha$, since a fixed
$f$ vanishes in sufficiently high degrees. Composition reverses the
order of the two completed elements. Testing the derivation or
multiplication identity at $1$ gives respectively
$\Delta\alpha=\alpha\otimes1+1\otimes\alpha$ or
$\Delta\alpha=\alpha\otimes\alpha$ with $\epsilon(\alpha)=1$,
in the completed tensor product. Testing at general $v$ proves
sufficiency by multiplicativity of the coproduct of $U$.
\end{proof}

As an example, over $\mathbb F_p$ the derivations in this commutant
are arbitrary locally finite sums of the left multiplication
operators dual to $e_i^{p^a}$, by the primitive calculation above.
The weight finiteness makes every such sum well defined. This explains
why the ordinary generators already suffice in the descent theorem,
even though the space of primitives grows on passage to a residue field.

\section{The homology of the augmentation}\label{homology}
The quotient by $t$ exhibits torsion of large prime power order. A different pattern holds for the derived tensor product at the augmentation. We compute it in both gradings. The argument uses a free resolution with exterior and divided power generators as in Tate's method \cite{Tate}.

Fix $p$ and put $R=\mathbb Z_{(p)}$. Index towers by $v=t$ and the variables $v=Z_i$. In each tower set $d_{v,0}=(p-1)/2$ if $v=t$ and $p\ge5$, and set all other $d_{v,j}=p$. Write $w_{v,0}=\mathrm{wt}(v)$ and $w_{v,j+1}=d_{v,j}w_{v,j}$. Define series in homological degree $s$ and weight $u$ by
\[
 E=\prod_v(1+s u^{w_{v,0}}),\qquad
 P_p=\prod_v\prod_{j\ge0}\frac{1+s u^{w_{v,j}}}{1-s^2u^{w_{v,j+1}}},
\]
where $v$ runs over the towers and $j$ over nonnegative integers. Each weight uses finitely many factors.

\begin{theorem}
In each bidegree the group $\operatorname{Tor}^{L}_a(\mathbb Z,\mathbb Z)_b$ has free rank $[s^a u^b]E$. Its $p$-primary torsion is a direct sum of copies of $\mathbb Z/p$, with multiplicity
\[
 [s^a u^b]\,\frac{P_p-E}{1+s}.
\]
In particular the torsion exponent in each weight is squarefree. In degree one the torsion has exactly one copy of $\mathbb Z/p$ in weight $w_{v,j}$ for each pair $(v,j)$ with $j>0$, counting repetitions.
\end{theorem}
\begin{proof}
The presentation below is a special case of the carry descriptions of generalized divided power algebras in \cite[\S3]{NS}. We verify it directly to retain the precise units.
Set $x_{v,0}=v$ and $x_{v,j+1}=x_{v,j}^{d_{v,j}}/p$. In an ordinary divided power tower the element at level $j$ is a unit times $\gamma_{p^j}(v)$, since the valuation of the factorial quotient for the $p$th power is one. In the exceptional tower the same holds starting at level one with $w=t^{(p-1)/2}/p$. Thus $L_R$ has presentation
\[
 R[x_{v,j}]/(x_{v,j}^{d_{v,j}}-p x_{v,j+1}).
\]
The indicated relations reduce monomials to bounded digits by decreasing total exponent. These digit monomials form an $R$-basis by the local formulas above.

Over $L_R$ take the free module given by the exterior algebra on $e_{v,j}$ in degree one and the divided power algebra on $f_{v,j}$ in degree two, of respective weights $w_{v,j}$ and $w_{v,j+1}$. Suppress $v$ and define the graded derivation
\[
 \partial e_j=x_j,\qquad
 \partial f_j=x_j^{d_j-1}e_j-p e_{j+1},\qquad
 \partial\gamma_k(f_j)=(\partial f_j)\gamma_{k-1}(f_j)\quad(k>0).
\]
The relations give $\partial^2=0$. Modulo $p$ this complex is the tensor product of periodic resolutions for the truncated polynomial factors. On one factor the maps alternate multiplication by $x$ and $x^{d-1}$, with image of either equal to the kernel of the other in the appropriate positive degree. Tensoring over the field preserves exactness in positive degrees. Each weight of the augmented complex over $R$ is bounded and finite free, so it too is exact. Indeed reduction modulo $p$ injects each homology group modulo $p$ into the homology of the reduction, and Nakayama's lemma applies.

Tensor with the augmentation $L_R\to R$. The differential becomes $p\delta$, where $\delta f_j=-e_{j+1}$ and $\delta e_j=0$, extended by the divided power rule. For $\delta$ the two factors on $f_j,e_{j+1}$ split into the constant and the contractible pairs $\gamma_k(f_j)\mapsto-e_{j+1}\gamma_{k-1}(f_j)$. Their tensor product contracts onto the exterior algebra on the $e_{v,0}$. In every weight the boundaries for $\delta$ are therefore a direct summand of its cycles. Replacing $\delta$ by $p\delta$ keeps the cycles and multiplies the boundaries by $p$. This gives the free ranks and the exponent assertion. The chain series is $P_p$, and every boundary of degree $a$ for $\delta$ has a paired source of degree $a+1$. Hence its boundary series is $(P_p-E)/(1+s)$. Finally the integral groups are finitely generated weight by weight by the normalized bar resolution, since $L$ is free with finite ranks in positive weights and $L_0=\mathbb Z$. Localization gives the stated integral conclusion.
\end{proof}

\subsection{Every power of the augmentation ideal}
Let $I=L_+$. The same local coordinates describe all the sublattices $I^r$ at once. For an exponent vector $(n,\mathbf a)$ put
\[
 M=\frac{t^n}{H_n}\prod_i\gamma_{a_i}(Z_i),\qquad N=n+\sum_i a_i .
\]
For the prime under consideration take $h=p$ when $p=2,3$ and $h=(p-1)/2$ otherwise. Write $n=kh+b$ with $0\le b<h$, and let $s_p$ denote digit sum. Define
\[
 B=b+s_p(k)+\sum_i s_p(a_i),\qquad
 U=v_p(k!)+\sum_i v_p(a_i!),\qquad B'=B+(p-1)U .
\]

\begin{proposition}\label{powers}
The ideal $I^r$ is diagonal in the displayed basis. Its intersection with $\mathbb Z M$ is zero for $r>N$. Otherwise it is generated by $M$ times the integer with prime valuations
\[
 \lambda_p(r)=
 \begin{cases}
 0&r\le B,\\
 \lceil(r-B)/(p-1)\rceil&B<r\le B',\\
 U+\lceil(r-B')/(h-1)\rceil&B'<r\le N .
 \end{cases}
\]
Consequently the torsion in every $I^r/I^{r+1}$ also has squarefree exponent in each weight.
\end{proposition}
\begin{proof}
Products of basis monomials are integer multiples of single basis elements. Work at $p$ and use the tower generators of the preceding proof. The normal digit monomial for $M$ has $B$ factors up to a unit. A monomial in the generators reduces to it by carrying $d_{v,j}$ copies at level $j$ into a single copy at level $j+1$, gaining a factor of $p$ per carry. It contributes to $I^r$ if its length is at least $r$, since $I$ is generated by the tower variables. Conversely these monomials span $I^r$.

Reverse the carries. Splitting one letter gains $p-1$ in length except at the final split into $t$'s, where it gains $h-1$. There are exactly $U$ splits available above the bottom Tate step and in all ordinary towers, by $(a-s_p(a))/(p-1)=v_p(a!)$. They can all be made first, working downwards, leaving $k$ possible bottom Tate splits. No such bottom split makes another split available. Thus a given number of splits produces the largest length by doing the $U$ larger gains first. The final length is $B'+k(h-1)=N$, and the least number of splits needed to reach $r$ is exactly the stated valuation. At sufficiently large primes $B=N$. The local descriptions therefore assemble over the integers. For $r<N$ the valuation can increase by at most one in a step, and for $r=N$ the corresponding quotient is free.
\end{proof}

For example, the coefficient of $\gamma_a(Z_i)$ in $I^r$ for $1\le r\le a$ must be a multiple of the gcd of the multinomial coefficients for ordered compositions of $a$ into $r$ positive parts. The first two cases of the formula give its valuation directly. For $t^n/H_n$ the third case records the extra cost of the short first step of the Tate tower.

\subsection{Multiplication on the normal cone}

The valuations in Proposition~\ref{powers} can be refined to a ring
presentation. In this calculation it matters whether one reduces before
or after taking the associated graded ring. Write
\[
 {\cal C}=\operatorname{gr}_I L=\bigoplus_{r\ge0}I^r/I^{r+1}
\]
and refer to $r$ as length. The original weight is retained as a second
grading. We compute the normal cone of the augmentation, with coordinate
ring $\mathcal C$. Its characteristic-$p$ fibre is generally much larger
than the associated graded algebra of $L/pL$.

Fix $p$ and keep $R=\mathbb Z_{(p)}$ and the tower notation from
Section~\ref{homology}. Let $X_{v,j}$ denote the length-one class of
$x_{v,j}$. Write $i=(v,j)$ and $i^+=(v,j+1)$. Call a step $i$ ordinary
if $d_{v,j}=p$. For $p\ge5$ the only other step is $(t,0)$,
and write $T_* = X_{t,0}$ and $h=(p-1)/2$ in this case.

\begin{theorem}\label{normalcone}
The algebra $R\otimes\mathcal C$ is generated by all $X_{v,j}$.
A complete set of relations consists of
\begin{align}
 p X_{v,j}&=0 &&(j\ge1),\label{conetors}\\
 X_i^p X_{k^+}&= X_k^p X_{i^+}
       &&(i,k\text{ ordinary}),\label{coneswap}\\
 T_*^h X_{i^+}&=0 &&(p\ge5,\ i\text{ ordinary}).\label{conekill}
\end{align}
\end{theorem}

\begin{proof}
Generation follows from the tower presentation of $L_R$.
Relation \eqref{conetors} is the initial term of a tower relation.
For \eqref{coneswap} both products already agree in $L_R$,
being $p x_{i^+}x_{k^+}$ there. For \eqref{conekill} the product in
$L_R$ also equals $x_{t,1} x_i^p$, of strictly greater length.

To prove completeness, keep fixed the exponent vector of the
corresponding rational monomial in $t,Z_i$ and the length $r$.
We use the carry calculation of Proposition~\ref{powers}. Start with
the unique normal digit monomial of length $B$. Draw one rooted tree
for each of its letters. A letter at level $j+1$ has $d_{v,j}$ children
at level $j$, and a level-zero letter is a leaf. Temporarily distinguish
equal letters by labels. A choice of splits amounts to choosing a set of
internal vertices containing the ancestors of each chosen vertex.
Its frontier consists of the letters after splitting. Conversely every
monomial of our exponent vector arises this way, by reversing any
complete carrying sequence.

In the exceptional case, suppose a split of $x_{t,1}$ into $h$ copies
of $t$ has occurred while fewer than $U$ ordinary splits have been made.
Some ordinary split is then available, because no ordinary split lies
below an exceptional one. Its unsplit letter $X_{i^+}$ together with
the $h$ copies of $T_*$ makes the monomial zero by \eqref{conekill}.
Every remaining monomial has either only ordinary splits or all the
ordinary splits followed by exceptional ones. Its length determines
the number of each kind uniquely. With all ordinary splits made, the
remaining exceptional choices give just one unlabelled monomial for
each length.

It remains to compare choices of the same number of ordinary splits.
For two distinct allowable sets $A_1,A_2$ of that size choose a vertex
in $A_1\setminus A_2$ with no chosen descendants in $A_1$, and one in
$A_2\setminus A_1$ whose ancestors all belong to $A_1$. Such choices
exist by taking a deepest and a shallowest vertex in the respective
differences. They are incomparable in the ancestor order. Reversing
the first split and performing the second changes the unlabelled
monomial by \eqref{coneswap} and decreases the symmetric difference.
This proves equality of all surviving choices.

Thus the proposed presentation has at most one generator of the
additive group for the fixed exponent and length. When $r<N$ a
higher-level letter is present, so that generator is killed by $p$.
For each surviving length $r<N$ the number of splits is precisely
$\lambda_p(r)$ and the next length needs one more split. Proposition
\ref{powers} shows that the class has order $p$ in the actual cone.
For $r=N$ the sole monomial consists of level-zero letters and freely
generates its component. There are no further relations.
\end{proof}

\begin{corollary}\label{conenil}
The characteristic-$p$ fibre of the normal cone is integral for
$p=2,3$. For $p\ge5$ it has two irreducible components and a
nilradical of nilpotence index exactly $(p-1)/2$. The nilradical of
$\mathcal C$ itself is not nilpotent.
\end{corollary}
\begin{proof}
For an arbitrary collection of entirely ordinary towers over
$\mathbb F_p$ consider the binomial algebra $A$ given by
\eqref{coneswap}. There is an embedding
\[
  A\longrightarrow\mathbb F_p[s,z_v:v\text{ a tower}],
       \qquad X_{v,j}\longmapsto s z_v^{p^j}.
\]
Indeed monomials with the same image have the same exponent vector
and length. The preceding argument for ordinary splits identifies
them, and different image monomials are independent. This proves
integrality for $p=2,3$.

For $p\ge5$ omit $T_*$ and regard $X_{t,1}$ as the initial letter of
a new ordinary tower. Let $A$ denote the resulting domain and $K$
its ideal generated by all the noninitial letters in these ordinary
towers. In particular $X_{t,1}$ is not one of the generators of $K$.
The quotient $A/K$ is polynomial in the initial letters. The fibre is
\[
 A[T_*]/T_*^h K.
\]
The two minimal primes come from $(T_*)$ and $K A[T_*]$.
Their intersection is $T_*K A[T_*]$, whose image is therefore the
nilradical. Its $h$th power is zero. If $X$ is any generator of $K$,
then $T_*^{h-1}X^{h-1}$ is nonzero in this presentation, since
$A$ is a domain.

The same witness lifts to $R\otimes\mathcal C$ by
\eqref{conekill}, with nonvanishing detected modulo $p$.
Localization commutes with taking the nilradical. Since these
indices are unbounded, no power of the integral nilradical vanishes.
\end{proof}

For example, at $p=5$ the class $X_{t,0} X_{t,2}$ has square zero
but is nonzero. In $L/pL$ the corresponding factor $t$ has
nilpotence index two. The two operations of forming the cone and
passing to the residue field preserve quite different parts of the
multiplicative structure.

\subsection{The cotangent complex and its torsion}

The tower presentation also gives the exact module of ordinary
K\"ahler differentials, including the part invisible after rationalization.
Set $A=R\otimes L$ for $R=\mathbb Z_{(p)}$. The symbols $x_{v,j}$
refer to elements of $A$ itself. For an ordinary step define
\[
 \theta_{v,j}=dx_{v,j+1}-x_{v,j}^{p-1}dx_{v,j}.
\]

\begin{proposition}\label{cotan}
The cotangent complex of $A$ over $R$ is concentrated in degree zero.
Its module $\Omega^1_{A/R}$ is the direct sum of the following
modules, endowed with the weights of their displayed generators.
\begin{enumerate}[label=\textup{(\roman*)}]
 \item Each tower starting with an ordinary step contributes $A\,dv$.
 \item Every ordinary step, including the ones above the first step
 in the exceptional tower, contributes $(A/pA)\,\theta_{v,j}$.
 \item For $p\ge5$ there is the additional summand
 \[
  M=\frac{A\,dt\oplus A\,dw}
          {A(h t^{h-1}dt-p\,dw)},\qquad w=x_{t,1},\quad h=(p-1)/2.
 \]
 Its torsion is generated by $t\,dw-hw\,dt$ and is isomorphic to
 $A/(p,t^{h-1})$ on this generator. The torsion-free image of $M$ in
 the rational differentials is
 $(A+A t^{h-1}/p)\,dt$.
\end{enumerate}
In particular $p$ kills all the torsion in $\Omega^1_{A/R}$.
\end{proposition}

\begin{proof}
For each finite collection of finite initial tower segments impose
the relations $x_i^{d_i}-p x_{i^+}$ within the segments.
These form a regular sequence in the corresponding polynomial ring.
One may impose them from the highest step downwards in each tower.
The next relation is monic in a still free variable, so multiplication
by it is injective. Each quotient has the monomial basis obtained by
keeping all but the highest exponents below the corresponding radix.
The highest exponent is unrestricted, and maps to the same pure
power in the rational algebra. In particular these finite rings
embed in $A$.

For such a complete intersection the two-term conormal complex
computes the cotangent complex \cite[Tag 08SH]{Stacks}. Passing to
the directed union gives the free two-term complex
\[
 \bigoplus_{i} A\,r_i\longrightarrow\bigoplus_i A\,dx_i,\qquad
 r_i\longmapsto d_i x_i^{d_i-1}dx_i-p\,dx_{i^+}
\]
in degrees $-1,0$. To justify this passage one can use the standard
simplicial free algebra resolution \cite[Tag 08PL]{Stacks}. Its
construction commutes with filtered colimits degreewise, as do
differentials and extension to the target algebra. The finite free
conormal models give these same maps on generators and relations
under inclusions of segments. Filtered colimits preserve exactness.
The displayed differential is injective, since in any nonzero finite
linear combination the uppermost chosen step of a tower gives
$-p$ times its coefficient at the next differential, and $A$ is
$p$-torsion-free.

For the cokernel, replace the $dx_{i^+}$ of ordinary steps by
$\theta_i$. This change is triangular with diagonal one and is
inverted by finite recursion at each level. Those relations become
$p\theta_i=0$, leaving only the first exceptional relation when
$p\ge5$. Rationalization of that relation sends
$dw$ to $h t^{h-1}dt/p$. A pair $(a,b)$ is in the kernel exactly if
$p a+h t^{h-1}b=0$. In $A/pA$ the annihilator of $t^{h-1}$ is
$(t)$, by the truncated polynomial description. Write
$b=tc+pe$. Substitution gives
$a=-hw c-h t^{h-1}e$, so the class is a multiple of
$t\,dw-hw\,dt$. It vanishes exactly when $tc\in pA$, equivalently
$c\in(p,t^{h-1})$ by the annihilator of $t$ modulo $p$.
This proves all assertions.
\end{proof}

This connects with the augmentation in two ways. Tensoring the free
two-term complex with $R$ by the augmentation sends each relation
to $-p\,dx_{i^+}$. Thus it has no negative cohomology at this point,
and the degree-zero module recovers the free and torsion classes of
$I/I^2$. Tensoring instead with $\mathbb F_p$ at the augmentation
makes the differential zero. There is then one class of degree $-1$
per tower step. These are exactly the weights of the generators $f_j$
of homological degree two in the resolution of Section~\ref{homology}.

\begin{corollary}
Let $M$ be an $A$-module free of $p$-torsion. An $R$-derivation
$A\to M$ is determined by its values on $t$ and the $Z_i$.
For $p=2,3$ these values may be specified arbitrarily. For $p\ge5$
the sole restriction is
\[
   t^{h-1}D(t)\in pM.
\]
In particular a derivation with $D(t)=1$ in $A$ exists at $2,3$
and fails to exist at every larger prime.
\end{corollary}
\begin{proof}
The ordinary relations determine the next value by
$D(x_{i^+})=x_i^{p-1}D(x_i)$. The exceptional step requires a unique
solution of $pD(w)=h t^{h-1}D(t)$, and $h$ is a unit.
The class of $t^{h-1}$ is nonzero in $A/pA$.
\end{proof}

\section{Ordinary zeta values in the full lattice}\label{sec:ord}
We use $\zeta(\mathbf{k})$ for the universal coefficients, with the same signs
as their numerical specializations. Write $L_{\mathbb Q}=\mathbb Q\otimes L$.
For odd $m\geq 3$ define the positive integer $c_m$ by
\[
  c_m\mathbb Z=\{[x^{m-1}y]\psi:\psi\in\Lambda_m\}.
\]
The depth-one quotient of the rational stable derivation algebra is
one-dimensional in every such weight
\cite[\S\S 2.2--2.3]{FurSDA}. This quotient is detected by the displayed
coefficient, since the component of a Lie polynomial containing just one $y$
is a multiple of $(\operatorname{ad}x)^{m-1}y$. This proves positivity.

\begin{theorem}\label{th:ordcontent}
The elements $u_m=\zeta(m)/c_m$, for all odd $m\geq3$, extend simultaneously
to divided power coordinates over $T$. In particular
\[
 L\cap\mathbb Q[t,\zeta(3),\zeta(5),\ldots]
   = T\otimes_{\mathbb Z}\Gamma_{\mathbb Z}(u_3,u_5,\ldots)
   \quad\text{in }L_{\mathbb Q}.
\]
This subring is a graded ring retract of $L$. For nonzero
$P=\sum_{n,\mathbf a} b_{n,\mathbf a}t^n\prod_m \zeta(m)^{a_m}$
with rational coefficients and like terms collected, the largest integer $e$
such that $P\in p^e L_{(p)}$ is
\[
 \min_{b_{n,\mathbf a}\ne 0}
 \left\{
 v_p(b_{n,\mathbf a})+v_p(H_n)
 +\sum_m\bigl(a_m v_p(c_m)+v_p(a_m!)\bigr)
 \right\}.
\]
Here $L_{(p)}=\mathbb Z_{(p)}\otimes L$ and $m$ runs over odd integers at least three.
\end{theorem}

\begin{proof}
Work modulo words containing two or more occurrences of $y$.
Every positive-degree term of a commutator group-like series contains a $y$.
Thus the substitution $x\mapsto gxg^{-1}$ in the action leaves the
one-$y$ part of the associator unchanged. Multiplication adds the two
one-$y$ parts. For the same reason the one-$y$ part of a group exponential
is that of its tangent vector, as is also seen from the exponential
recursion. The initial associator is even. Consequently
\[
 \zeta(m)=-\sum_j [x^{m-1}y]e_{m,j}\,Z_{m,j}.
\]
In particular there are no contributions from products of generators of
lower weights. Dividing the row by $c_m$ makes it primitive. Complete this
row to a unimodular matrix in each odd weight. The multinomial formula
shows that these transformations and their inverses preserve the integral
divided power algebra. The resulting basis gives the intersection by
coefficient comparison and gives a retraction by sending the unused
coordinates and all their positive divided powers to zero. The coefficient
of the corresponding basis vector for a term of $P$ is
$b_{n,\mathbf a}H_n\prod_m c_m^{a_m}a_m!$, proving the formula.
\end{proof}

\subsection{The prime two}
\begin{theorem}\label{th:ordtwo}
For $r\geq1$ one has
\[
  v_2(c_{2r+1})=d_r,\qquad d_r=2r-2-v_2(r).
\]
Over $\mathbb Z_{(2)}$, the individual Hoffman values
$\zeta(3,\{2\}^{r-1})$ can simultaneously replace $u_{2r+1}$ as coordinates.
\end{theorem}

\begin{proof}
Use the motivic identification and the Hoffman basis over
$R=\mathbb Z_{(2)}$ from \cite{Brown,Hirose}. Put
$V_i=\zeta(\{2\}^i)$ with $V_0=1$.
For $a+b+1=r$, the motivic form of Zagier's formula \cite{Zagier}, proved by Brown \cite[Theorem 4.3]{Brown}, gives
\begin{align*}
 \zeta(\{2\}^a,3,\{2\}^b)
 &=\sum_{j=1}^r C_j(a,b)\,\zeta(2j+1)V_{r-j},\\
 C_j(a,b)&=2(-1)^j\left\{\binom{2j}{2a+2}
  -(1-2^{-2j})\binom{2j}{2b+1}\right\}.
\end{align*}
The identity $(2b+1)\binom{2j}{2b+1}=2j\binom{2j-1}{2b}$
shows that $2^{d_j} C_j(a,b)\in R$. For $(a,b,j)=(0,r-1,r)$ it is a unit,
since the odd-index binomial coefficient then equals $2r$ and the
first term after scaling is even. By induction on $r$, this expresses
$2^{-d_r}\zeta(2r+1)$ as an $R$-linear combination of the Hoffman values containing a single three and products of smaller normalized odd zetas with $V_i$.
In particular it belongs to $L_{(2)}$.

For sharpness, the $r$ Hoffman values with a single three are part of an $R$-basis.
Their rational span equals that of the $r$ elements
$\zeta(2j+1)V_{r-j}$ by the formula and their linear independence.
Consequently their $R$-span is the intersection of that rational subspace
with $L_{(2)}$. On this intersection the coefficient of $\zeta(2r+1)$
in the latter rational basis lies in $2^{-d_r}R$. This excludes any further
division by two. The same unit calculation gives a triangular change of
coordinates with unit diagonal up to rescaling. Its inverse is integral
by induction, and the divided powers of the new and old coordinates are
integral by divided power closure.
\end{proof}

\subsection{Dilation and odd primes}

\begin{theorem}\label{th:ordstretch}
For every prime $p$, every $a\geq0$ and every nonempty admissible index
$\mathbf{k}=(k_1,\ldots,k_d)$, one has
\[
  \zeta(p^a k_1,\ldots,p^a k_d)\in p^a L.
\]
The same divisibility holds for numerical values, without any independence
hypothesis.
\end{theorem}

\begin{proof}
Let $B$ be the free abelian group on admissible indices with the stuffle
product of \cite{HoffmanQS}, and let $B_+$ be spanned by the nonempty ones.
Evaluation $E:B\to L$ is multiplicative by Furusho's generalized double
shuffle theorem \cite[Theorem 0.2]{FurDS}. In the admissible case the
regularization factor contributes nothing. Dilation of every entry by $p$
defines a ring endomorphism $\delta$ of $B$, since it commutes with addition
of merged entries. For $b\in B_+$,
\[
  b^p=\delta b+p q,\qquad q\in B_+.
\]
Indeed, on $p$ identical indices the cyclic group permutes the labelled
stuffle patterns. A pattern assigns the entries of each copy to strictly
increasing output positions, jointly exhausting all positions. In a fixed
pattern every copy uses the same positions, so the unique fixed pattern
gives the dilation. All other orbits have size $p$. Additivity modulo $p$
extends this to $b$.

For $a=1$ the result now follows from $E(b)^p\in pL$ by divided power
closure. For $a\geq2$ use
\[
 E(\delta^a b)=E(\delta^{a-1} b)^p-pE(\delta^{a-1} q).
\]
The induction hypothesis and $p(a-1)\geq a$ prove the assertion.
This argument iterates dilation on the free stuffle algebra, so it
requires no preservation of period relations by dilation.
\end{proof}

\begin{corollary}\label{cor:ordp}
For odd $m\geq3$ and odd prime $p$ one has
\[
  v_p(c_m)\ \geq\ v_p(m)-\mathbf 1_{\{m\text{ is a power of }p\}}.
\]
Suppose in addition that $p$ satisfies Vandiver's conjecture, namely that
$p$ does not divide the class number of the maximal real subfield of the
$p$th cyclotomic field. Put $k=\lfloor(m-3)/(p-1)\rfloor$. Then
\[
 v_p(c_m)\leq v_p((kp)!)-v_p((m-1)!).
\]
In particular under this hypothesis, for $p\geq5$,
\[
 v_p(c_m)=\mathbf 1_{\{m=3p\}}\quad (3\leq m<4p-1,\ m\text{ odd}),
 \qquad v_p(c_{bp})=1\quad(3\leq b<p,\ b\text{ odd}).
\]
\end{corollary}

\begin{proof}
For the lower bound, divide the index by the largest power of $p$
leaving an index at least two and use Theorems~\ref{th:ordcontent}
and~\ref{th:ordstretch}. For the upper bound, the depth-one functional
on Ihara's integral stable derivations has image contained in
$c_m\mathbb Z$. Indeed the defining integral Lie word $f$ in the
normalization $D_f(x)=0$, $D_f(y)=[y,f]$ satisfies the rational
Grothendieck--Teichm\"uller equations, and the functional reads off the
coefficient of $(\operatorname{ad}x)^{m-1}y$ modulo terms of depth at
least two, up to sign \cite[\S\S 2.2, 5]{FurSDA}.
Even if integrality is imposed on $D_f$, integrality of $[y,f]$
implies that of $f$. For a word $w$ starting in $x$, the coefficient
of $wy$ in $[y,f]$ is $-[w]f$. For a word starting in $y$, the same
comparison reduces its initial run of $y$'s by moving one to the end.
The pure $y$ term vanishes.
Thus $c_m$ divides the positive image generator denoted by $N_m$
in \cite[Corollary~7 in the preprint]{Sharifi}, and that corollary gives the bound.
No integral surjectivity of the Galois representation is needed.

For $m<4p-1$ one has $k\leq3$ and $m-1<p^2$. The upper bound is
$k-\lfloor(m-1)/p\rfloor$, which vanishes except at $m=3p$,
where it is one. For $m=bp$ in the given range, $k=b$ and the
upper bound equals $v_p(bp)=1$. In both cases the lower bound agrees.
\end{proof}

\subsection{Repetitions and bases at a prime}

Write $\{m\}^n$ for $n$ consecutive entries equal to $m$. In the formal
power series ring over $L_{\mathbb Q}$ one has for every $m\geq2$
\[
 \sum_{n\geq0}\zeta(\{m\}^n)X^n
 =\exp\left(\sum_{j\geq1}(-1)^{j-1}\frac{\zeta(jm)}{j}X^j\right).
\]
Indeed, in the stuffle algebra the repeated indices are the elementary
symmetric functions of the letters $X_i^m$ and the single indices
$jm$ are their power sums. This follows by representing an index
$(k_1,\ldots,k_d)$ by $\sum_{i_1<\cdots<i_d}X_{i_1}^{k_1}\cdots X_{i_d}^{k_d}$.
These sums have disjoint monomial supports. Multiplication gives precisely
the stuffle law, and expansion of $\prod_i(1+X_i^m X)$ gives the formula
before evaluation.

\begin{theorem}\label{th:orddigits}
For odd $m\geq3$, projection to the single divided power factor on $u_m$
sends $\zeta(\{m\}^n)$ to $c_m^n u_m^n/n!$. In particular
$\zeta(\{3\}^n)$ is primitive for every $n$, and for every prime $p$ there
is a $\mathbb Z_{(p)}$-basis of $L_{(p)}$ consisting of monomials in
individual admissible zeta values with each exponent less than $p$.
The following values can all be included among the monomial generators.
\begin{itemize}
\item $t$, with exponent less than $(p-1)/2$ if $p\geq5$,
\item $\zeta(\{m\}^{p^i})$ for all $i\geq0$ and all odd $m\geq3$ with $p\nmid c_m$.
\end{itemize}
At two the generators can all be Hoffman values and can include
$\zeta(3,\{2\}^{r-1})$ for every $r\geq1$ and
$\zeta(\{2\}^{2^i})$ for every $i\geq0$.
\end{theorem}

\begin{proof}
Project the series identity to the indicated factor. Every term of the
exponent with $j>1$ vanishes by Theorem~\ref{th:ordcontent} and the
even zeta formula. The first assertion follows, and $c_3=1$ since
the weight-three lattice is generated by $\zeta(3)$ by duality.

In $A=L/pL$, the quotient $A_+/(A_+)^2$ has basis the digit generators
of the truncated polynomial presentation. The stipulated repetitions
project to units times the corresponding digit generators in their
one-variable factors. Their weights are distinct since equality
$mp^i=m'p^{i'}$ with $i>i'$ would force $p\mid c_{m'}$ by
Theorem~\ref{th:ordstretch}. They are independent in the quotient
also together with $t$. At two only $m=3$ occurs by
Theorem~\ref{th:ordtwo}. The prescribed values of odd weight
greater than three are independent there by the same theorem.
The remaining prescribed Tate digits are independent since
$V_n=6^nt^n/(2n+1)!$ is a unit multiple of $t^n/n!$ at two.
Here $V_n$ follows from the series identity for $m=2$ and the even
zeta formula, or from the motivic evaluation in \cite{Brown}.

Extend this independent set weight by weight to a basis of the quotient
using individual values, which span, and at two use Hoffman spanning
\cite{Hirose}. The lifts generate $A$ by induction on weight. All
positive elements have $p$th power zero there, and the extra shorter
truncation for $t$ holds when $p\geq5$. Thus the new generators give
a surjection from a truncated polynomial algebra with the same graded
dimensions as $A$. It is an isomorphism. In each weight the lifted
monomials now give a basis over $\mathbb Z_{(p)}$ by the unit determinant
criterion.
\end{proof}

\subsection{An all-prime formula for repetitions}

Here and below write $\nu_p(f)$ for the largest integer $e$ with
$f\in p^eL_{(p)}$, for $0\ne f\in L_{\mathbb Q}$, and put
$\nu_p(0)=+\infty$. For a fixed odd $k\ge3$, define
\[
 \beta_q=-\frac{(-24)^q B_{2q}}{2(2q)!},\qquad
 C_0^{(k)}=1,\qquad
 C_r^{(k)}=-\frac1{2r}\sum_{j=1}^r\beta_{kj} C_{r-j}^{(k)}
       \quad(r\ge1).
\]
This is a rational recurrence involving only Bernoulli numbers. Set
$\lambda_{p,r}^{(k)}=v_p(C_r^{(k)}H_{kr})$, allowing infinity.
\begin{proposition}\label{allreps}
For every $n\ge0$,
\[
 \nu_p(\zeta(\{k\}^n))=
 \min_{2r+\sum_{j\ {\rm odd}}j a_j=n}
 \left(\lambda_{p,r}^{(k)}
       +\sum_{j\ {\rm odd}} a_j\big(v_p(c_{kj})-v_p(j)\big)\right).
\]
Every finite summand in this minimum is nonnegative. Moreover
$\zeta(\{k\}^n)$ survives modulo $p$ precisely when $n$ can be written
as $2r$ with $\lambda_{p,r}^{(k)}=0$, plus a sum of odd integers $j$
satisfying $v_p(c_{kj})=v_p(j)$, repetitions allowed.
\end{proposition}
\begin{proof}
In the series for repetitions the part coming from even indices of
the exponent has the form
\[
 \exp\left(-\sum_{j\ge1}\frac{\zeta(2kj)}{2j}X^{2j}\right)
      =\sum_{r\ge0}C_r^{(k)}t^{kr}X^{2r}.
\]
Differentiate logarithmically and use Lemma~\ref{evens} to get the
recurrence. The coefficients belong to $T$ because projection from
$L$ killing all positive divided powers of the non-Tate coordinates
takes the repetition series to this series. Hence
$\lambda_{p,r}^{(k)}\ge0$. For the odd factors, apply
Theorem~\ref{th:ordstretch} to the index $kj/p^{v_p(j)}$, which
is at least $k$. This proves the other nonnegativities.
A tuple $(r,(a_j))$ contributes at the coordinate
$(t^{kr}/H_{kr})\prod_j\gamma_{a_j}(u_{kj})$. The coordinates of
distinct tuples are distinct, so their valuations cannot cancel.
The criterion follows.
\end{proof}

In particular the formula involves only a one-dimensional even
recurrence and a minimum over partitions. It needs no expansion of
general values of depth $n$. At two we will remove the even recurrence
entirely in Theorem~\ref{th:ordrepeat}.

\subsection{Exact odd contents through weight fifteen}

The next calculation uses the known dimensions $g_m$ and only a subset
of the double shuffle equations. It does not assume that double shuffle
characterizes the Grothendieck--Teichm\"uller Lie algebra in general.

\begin{proposition}\label{prop:ordsmall}
In the full integral lattice the odd depth-one contents are
\[
\begin{array}{c|rrrrrrr}
m&3&5&7&9&11&13&15\\ \hline
c_m&1&2&16&144&768&1536&552960 .
\end{array}
\]
For instance $\zeta(9)/144$ and $\zeta(11)/768$ are both integral and
primitive. The contents of all polynomials in these two values and $t$
are then determined by Theorem~\ref{th:ordcontent}.
\end{proposition}

\begin{proof}
Here are the exact finite calculation and intermediate matrices for
reproduction. Use $x<y$. List all length-$m$ words $w$ strictly smaller
in lexicographic order than every nonempty proper suffix, with at most
$(m-1)/2$ occurrences of $y$. Order first by increasing number of $y$'s
and then lexicographically, numbering from zero.
Define $B(w)=w$ for letters. For longer words take the longest proper
Lyndon suffix $v$ and set $B(w)=[B(u),B(v)]$ for $w=uv$.
Form the columns
\[
 P_w=B(w)(x,y)-B(w)(y,x).
\]
These give integral coordinates for all antisymmetric Lie polynomials
in odd weight $m$. Indeed, the component with fewer $y$'s than $x$'s
determines the complementary component by antisymmetry. The Lyndon
bracket basis on the first component is unitriangular at its leading
words \cite[Chapter 5]{Reut}, hence an integral word polynomial has
integral coordinates. The first coordinate reads off $[x^{m-1}y]$.

For a composition $a=(a_1,\ldots,a_d)$ of $m$, set
\[
 Q_w(a)=(-1)^d[x^{a_1-1}y\cdots x^{a_d-1}y]P_w.
\]
Here the parts are in word order. For every pair of nonempty compositions
$a,b$ of combined weight $m$ and combined length less than $m$, take the
row with entries $Q_w(a*b)$, extended linearly over the stuffle.
The empty composition acts as unit, and the recursion, with juxtaposition
denoting prefixing, is
\[
 (i a)*(j b)=i(a*(j b))+j((i a)*b)+(i+j)(a*b).
\]
All rows annihilate $\mathfrak{grt}_{1,m}(\mathbb Q)$ in these coordinates.
In fact, apply \cite[Theorem 0.2 and equations (1.4)--(1.5)]{FurDS}
to the group exponential of a Lie element and take its linear term.
The series correction in weight $m$ is then supported on the composition
of $m$ ones, which cannot occur in these rows. The linearized group-like
identity gives exactly the stated vanishing, including for parts equal
to one.

The following table specifies how many initial rows $s$ suffice. Enumerate
in nested increasing order by combined length $d=2,\ldots,m-1$, weight
$i=1,\ldots,(m-1)/2$ of $a$, length $e=1,\ldots,d-1$ of $a$,
then $a$ and $b$ in lexicographic order among compositions of weights
$i,m-i$ and lengths $e,d-e$, respectively. Count zero rows too.
In rational elimination pivot on the largest available column index.
The table gives the total number $N$ of columns and the indices $J$ of
the nonpivot columns.
\[
\begin{array}{r|r r r l r}
 m&N&s&g_m& J & D\\ \hline
 3&1&1&1&0&1\\
 5&3&2&1&0&2\\
 7&9&9&1&0&16\\
 9&28&52&1&0&144\\
 11&93&311&2&0,7&768\\
 13&315&1718&3&0,8,10&1536\\
 15&1091&8933&4&0,9,11,130&552960
\end{array}
\]
For clarity, the precise elimination can be carried out with integers.
Keep a pivot row $R_i$ for each occupied index $i$. While the current
row $R$ is nonzero, take its last nonzero index $i$. If free, store $R$
at $i$ and proceed to the next row. Otherwise replace it by
$(R_i)_i R-R_i' R_i$, where $R_i'$ denotes the current entry of $R$
at $i$, and divide out the gcd of nonzero entries if any. Since
$|J|=g_m$, the rational kernel equals the desired Lie space by dimension.

To recover the saturated lattice, write the solution as $Mu$, where
$u$ is the column of free coordinates in increasing order. In increasing
order of $i$, take $M_i$ to be the corresponding unit row for $i\in J$
and otherwise set
\[
 M_i=-\sum_{j<i}(R_i)_j M_j/(R_i)_i.
\]
The last column $D$ in the table is the least common denominator of $M$.
For an additional check, the upper triangular column Hermite forms
of $(DM)^{\mathsf T}$, omitting zero columns, are $(1)$ for $m\leq9$
and then, in order,
\[
 \begin{pmatrix}1&0\\0&192\end{pmatrix},\quad
 \begin{pmatrix}1&0&0\\0&192&12\\0&0&24\end{pmatrix},\quad
 \begin{pmatrix}
 1&0&0&0\\0&17280&10800&0\\0&0&4320&0\\0&0&0&276480
 \end{pmatrix}.
\]
In each case the first unit vector lies in the integer span of the
rows of $DM$. Thus $Mu$ integral forces the first entry of $u$ to
belong to $D\mathbb Z$. Conversely $u=D(1,0,\ldots,0)^{\mathsf T}$
gives an integral solution attaining this value. This proves $c_m=D$.
\end{proof}

\subsection{The subring generated by symmetrized values}

For a multiset of integers at least two, sum the corresponding values
over the \emph{distinct} orderings, counting each ordering once.
Compare Hoffman's symmetric sum identities \cite{HoffmanSym}, in which the sum is over labelled permutations. Multiplicities have arithmetic consequences over the integers.
Let $S\subset L$ be the graded ring generated by all these sums.
Write $S^{\mathrm{dp}}$ for the smallest graded subring of $L$ containing
$S$ and closed under divided powers of positive-weight elements. For $m\ge2$
put
\[
 b(m)=\operatorname{lcm}\{a\geq1:a\mid m,\ m/a\geq2\}
 =\begin{cases}
 m/p & \text{if }m\text{ is a power of a prime }p,\\
 m   & \text{otherwise}.
 \end{cases}
\]
The two definitions agree by examining the largest power of each prime
among the proper divisors.

\begin{theorem}\label{th:ordsym}
The divided power closure and the additive saturation of $S$ in $L$ are
given respectively by
\begin{align*}
 S^{\mathrm{dp}}&=T\otimes_{\mathbb Z}
 \Gamma_{\mathbb Z}\bigl(\zeta(m)/b(m): m\geq3\text{ odd}\bigr),\\
 L\cap(\mathbb Q S)&=T\otimes_{\mathbb Z}
 \Gamma_{\mathbb Z}\bigl(\zeta(m)/c_m: m\geq3\text{ odd}\bigr).
\end{align*}
In the divided monomial bases their inclusion is diagonal, with entries
$\prod_m(c_m/b(m))^{a_m}$ for Tate index $n$ and odd exponents
$(a_m)_m$. For example the entry corresponding to a single factor in
weight nine is $144/3=48$.
\end{theorem}

\begin{proof}
First $S$ is generated as an ordinary ring by the repetitions
$\zeta(\{k\}^a)$, $k\geq2$. In the symmetric function description above,
multiply the elementary symmetric functions for each distinct part $k$
with order equal to its multiplicity. The terms with disjoint supports
give the desired sum with coefficient one. All remaining terms are
symmetric and supported on fewer variables, hence integer combinations
of shorter sums with all entries still at least two. Induction proves
the assertion. The series identity for repetitions now gives
$\mathbb Q S=\mathbb Q[t,\zeta(3),\zeta(5),\ldots]$, so
Theorem~\ref{th:ordcontent} gives the second equality.

The formal logarithm of a series with constant term one and positive-weight
coefficients in positive degrees preserves membership of its nonconstant
coefficients in a divided power closed subring. Indeed $x^j/j=(j-1)!x^j/j!$,
and the multinomial expansion works coefficient by coefficient.
The exponential of a series with zero constant term has the analogous
property. Taking logarithms and exponentials in the repetition identity
therefore shows that $S^{\mathrm{dp}}$ is exactly the divided power
closure of the elements $\zeta(ak)/a$ for $k\geq2$ and $a\geq1$.
In weight $m$ the additive span of these elements is generated by
$\zeta(m)/b(m)$ by B\'ezout's identity.

The even elements lie in $T$ and their divided power closure contains
all of $T$. To see the latter claim it suffices to localize at each prime
in each weight. For $p=2,3$ use $t$ and its divided powers.
For $p\geq5$ put $h=(p-1)/2$. Then
$\zeta(\{2\}^h)=6^h t^h/p!$ gives a unit multiple of $t^h/p$ over
$\mathbb Z_{(p)}$. Its divided powers together with $t$ generate the
local Tate factor. This repetition belongs already to the divided power
closure of the even elements by the same exponential identity.

Finally the first displayed ring is itself closed under divided powers.
This holds on $T$ by its intersection description and on each divided
power factor because $(x^a/a!)^j/j!$ is an integral multiple of
$x^{aj}/(aj)!$, the multiplier counting partitions into equal blocks.
Products follow from $(xy)^j/j!=x^j(y^j/j!)$ for $y$ of positive
weight, and sums from the multinomial formula. This proves the first
equality. The diagonal entries follow by substitution.
\end{proof}

\subsection{Exact dyadic divisibility of repeated odd indices}

For a nonzero $f\in L_{\mathbb Q}$ put
$\nu_2(f)=\max\{e\in\mathbb Z:f\in 2^eL_{(2)}\}$, and set
$\nu_2(0)=+\infty$. Write $d(k)=k-3-v_2((k-1)/2)$ for odd $k\geq3$,
so $d(2r+1)=d_r$.

\begin{theorem}\label{th:ordrepeat}
For odd $k\geq3$ and all $n\geq0$,
\[
 \nu_2\bigl(\zeta(\{k\}^n)\bigr)
  =\min_{\substack{\sum j a_j=n\\ j\ {\rm odd},\ a_j\geq0}}
    \sum_{j\ {\rm odd}} a_j d(kj).
\]
For each fixed $k$, the answer is $n d(k)$ for all $n$ if and only if
\[
 v_2((kj-1)/2)\leq 3(j-1)+j v_2((k-1)/2)
 \quad\text{for every odd }j\geq3.
\]
This test is finite, since it suffices to check $j$ with
$2^{3(j-1)+2}<kj$. The first odd $k$ where linearity fails is $171$.
In fact $\nu_2(\zeta(\{171\}^3))=502$, whereas $3d(171)=504$.
\end{theorem}

\begin{proof}
Separate the exponential series for repetitions into its odd and even
parts in the exponent. In the exponential of the odd part the term
indexed by $(a_j)$ is
\[
 \prod_{j\ {\rm odd}}
 \left(\frac{c_{kj}}{j}\right)^{a_j}
 \frac{u_{kj}^{a_j}}{a_j!}\ X^{\sum j a_j}.
\]
The coefficient in the divided power basis has valuation
$\sum a_j d(kj)$. Distinct partitions give distinct coordinates.

Write the even factor as
\[
 \sum_{r\geq0} E_r X^{2r}
   =\exp\left(-\sum_{j\geq1}
       \frac{\zeta(2kj)}{2j}X^{2j}\right).
\]
We claim $\nu_2(E_r)\geq 2r(k-2)$. Write $s_2$ for binary digit sum.
The even zeta formula, the von Staudt--Clausen theorem at two and
Legendre's formula give
\[
 v_2\left(\frac{\zeta(2q)}{t^q}\right)
 = v_2\left(\frac{24^q B_{2q}}{2(2q)!}\right)
 =q-2+s_2(q).
\]
Here $B_{2q}$ denotes the Bernoulli number in the convention $B_2=1/6$.
For a term of $E_r$ indexed by $\sum j b_j=r$, the coefficient of the
Tate basis element $t^{kr}/H_{kr}$ has valuation
\[
 2kr-s_2(kr)+\sum_j b_j s_2(kj)
   -\sum_j b_j(3+v_2(j))-\sum_j v_2(b_j!).
\]
Indeed $v_2(H_{kr})=kr-s_2(kr)$. Subadditivity of binary digit sum,
$v_2(b_j!)\leq b_j$ and $4+v_2(j)\leq4j$ give the claim term by term.

Hence any contribution using $E_r$ with $r>0$ has strictly larger
valuation than adding $2r$ parts of size one to the odd partition,
since $d(k)\leq k-3$. Moreover the contributions with $r=0$ are
unchanged by projection to Tate degree zero, which kills all others.
This proves the minimum formula. Taking $n=j$ tests each potential
improvement over the partition into ones. Comparing $d(kj)$ with $j d(k)$
gives the stated criterion and its finite bound.

For $k\leq171$ no $j\geq5$ satisfies $2^{3(j-1)+2}<kj$, since
$2^{3(j-1)+2}/j$ increases in that range. At $j=3$ a violation requires
$3k\equiv1\pmod{256}$. The first solution with $k\geq3$ is $171$,
for which $d(513)=502$. This proves the final assertions.
\end{proof}

\begin{corollary}
For each fixed odd $k\geq3$ the function
$f_k(n)=\nu_2(\zeta(\{k\}^n))$ is eventually linear on each residue
class modulo an effectively computable integer. In particular
\[
  f_{171}(n)=168n-2\lfloor n/3\rfloor \qquad(n\geq0).
\]
\end{corollary}
\begin{proof}
Let $J$ consist of $1$ and the finitely many odd $j$ with
$d(kj)<j d(k)$. Other parts can be replaced by ones.
Choose $a\in J$ minimizing $d(ka)/a$. Replacing $a$ copies of a part
$j\ne a$ by $j$ copies of $a$ never increases the valuation. Thus a
minimum can be attained with at most $a-1$ copies of every other part.
If $n\geq (a-1)\sum_{j\in J\setminus\{a\}} j$, such a minimum for $n+a$
must contain $a$ as a part. Removing it and, conversely, adjoining it
to a minimum for $n$, gives $f_k(n+a)=f_k(n)+d(ka)$.
For $171$ the only advantageous replacement is a part of size three
in place of three ones, saving two at each use.
\end{proof}

\section{The integral ring of symmetric sums}\label{symmring}

The passage to divided powers in Theorem~\ref{th:ordsym} discards
information. We now compute $S$ itself. The answer separates two
features. At odd primes there is one polynomial variable in every odd
weight at least three. At two each such variable acquires all of its
divided powers. The coefficient of the leading single zeta value in a
variable also depends on the weight.

Let
\[
 J_n=2^{v_2(n!)}\prod_{p\geq5}
              p^{\lfloor 2n/(p-1)\rfloor},
 \qquad T_0=\bigoplus_{n\geq0}\mathbb Z\,t^n/J_n .
\]
The product runs over primes as in \eqref{denom}. Write
$e_a[k]=\zeta(\{k\}^a)$ and $e_0[k]=1$. For each odd $m\geq3$ choose
integers $\epsilon_{m,a}$ satisfying
\[
 \sum_{\substack{a\mid m\\a<m}}\frac{\epsilon_{m,a}}a=\frac1{b(m)}
\]
and put
\begin{equation}\label{eta}
 \eta_m=\sum_{\substack{a\mid m\\a<m}}\epsilon_{m,a}e_a[m/a].
\end{equation}
These choices are possible by the gcd identity in
Theorem~\ref{th:ordsym}. Since $a$ here is odd, the leading term in
the exponential formula has positive sign. Thus in ordinary zeta
coordinates $\eta_m=\zeta(m)/b(m)$ plus a polynomial in smaller
weights.

\begin{theorem}\label{Sglobal}
Both rings have simultaneous $\mathbb Z$-bases. For $n\ge0$ and finitely supported nonnegative exponents $a_m$ indexed by odd $m\ge3$, the bases are
\begin{align}
 S: \qquad &\frac{t^n}{J_n}\prod_m
                 \frac{\eta_m^{a_m}}{2^{v_2(a_m!)}},\label{Sbasis}\\
 S^{\mathrm{dp}}:\qquad
 &\frac{t^n}{H_n}\prod_m\frac{\eta_m^{a_m}}{a_m!}.\label{Sdpbasis}
\end{align}
In particular $S\cap\mathbb Q[t]=T_0$ and
$S^{\mathrm{dp}}/S$ is the direct sum of the cyclic groups of orders
\[
 \frac{H_n}{J_n}\prod_m \frac{a_m!}{2^{v_2(a_m!)}} .
\]
Any choices in \eqref{eta} work. The two presentations use the same
odd coordinates, whereas the diagonalization of
$(L\cap\mathbb Q S)/S^{\mathrm{dp}}$ in Theorem~\ref{th:ordsym}
uses the single zeta coordinates.
\end{theorem}

\subsection{The even subring}

\begin{lemma}\label{Seven}
The subring generated by $e_a[k]$ with $k$ even is $T_0$.
In particular its localizations at $2$, $3$ and $p\ge5$ are respectively
\[
 \Gamma_{\mathbb Z_{(2)}}(t),\qquad
 \mathbb Z_{(3)}[t],\qquad
 \mathbb Z_{(p)}[t,t^{(p-1)/2}/p].
\]
\end{lemma}
\begin{proof}
The elementary symmetric functions of $X_i^{2\ell}$ are integral
polynomials in those of $X_i^2$. For example, apply the fundamental
theorem of symmetric polynomials in a finite alphabet and then enlarge
the alphabet beyond the total degree. Specialization of the last
variable to zero gives compatibility by uniqueness. This use of
symmetric functions takes place before evaluation, in the model of
Section~\ref{sec:ord}. The ring in question is therefore generated
by $V_a=e_a[2]=6^at^a/(2a+1)!$.

At two, $v_2((2a+1)!)=a+v_2(a!)$, giving the first assertion.
At three, $v_3((2a+1)!)\le a$, giving the second since $V_1=t$.
For $p\ge5$ write $h=(p-1)/2$. Legendre's formula implies
$v_p((2a+1)!)\le\lfloor a/h\rfloor$. The bound is attained in every
degree $2a$ by the product $V_h^{\lfloor a/h\rfloor}t^{a\bmod h}$,
because $2h+1=p$. This proves the local descriptions. Equality
of the global lattices follows degree by degree by localization.
\end{proof}

For general products of single even zetas one can also read off the exact
content in the full lattice. For $a_i\geq0$ of finite support and
$n=\sum i a_i$, the valuation is
\[
 v_p(H_n)+\sum_i a_i
 \big(i v_p(24)+v_p(B_{2i})-v_p(2)-v_p((2i)!)\big).
\]
Here positive Bernoulli valuations are retained. The proof of
Lemma~\ref{Seven} avoided them by taking the complete family of
repetitions. For instance $J_2=10$ and $H_2=10$, while $J_3=70$ and
$H_3=210$. Thus $T_0$ first differs from $T$ in weight six.

\subsection{Separation at an odd prime}
Fix an odd prime $p$, and put $R=\mathbb Z_{(p)}$ and
$S_R=R\otimes S$. We use the power sum and complete symmetric function
identity, also called the ghost component identity in the Witt vector
description \cite[\S9.54]{Hazewinkel}. The required factorization is
proved here to track integrality at the coefficient level. For each $k\ge2$
define
\begin{align*}
 H[k](X)&=\left(\sum_{n\geq0}e_n[k](-X)^n\right)^{-1}
          =\exp\left(\sum_{j\geq1}\zeta(kj)X^j/j\right),\\
 W[k](X)&=\exp\left(\sum_{a\geq0}\zeta(kp^a)X^{p^a}/p^a\right).
\end{align*}
The notation $H[k]$ here denotes a power series, as distinct from the
integer $H_n$. With $\mu_{\rm ar}$ the arithmetic M\"obius function,
formal logarithms give
\begin{equation}\label{typical}
 W[k](X)=\prod_{\substack{d\geq1\\ p\nmid d}}
 H[kd](X^d)^{\mu_{\rm ar}(d)/d},
 \qquad
 H[k](X)=\prod_{\substack{d\geq1\\ p\nmid d}}
 W[kd](X^d)^{1/d}.
\end{equation}
Indeed the coefficient in the first logarithm is multiplied by the sum
of $\mu_{\rm ar}$ over the prime-to-$p$ divisors of the index. In the
second expression there is exactly one decomposition of each index as
$d p^a$ with $p\nmid d$.

If $q\in R$, then $\binom{q}{n}\in R$ for every $n$. Approximate $q$ by
nonnegative integers $p$-adically and use continuity of the fixed
rational polynomial. Consequently both products in \eqref{typical}
preserve membership in $R$-subalgebras. Each coefficient involves only
finitely many factors. In particular all coefficients of all $W[k]$
lie in $S_R$ and together they generate $S_R$.

\begin{lemma}\label{pgen}
Let
\[
 \mathcal K_p=\{k\ge3:k\text{ odd},\ p\nmid k\}\ \cup\ \{p\},
 \qquad Y_{k,a}=[X^{p^a}]W[k](X).
\]
Then
\[
 S_R=(R\otimes T_0)[Y_{k,a}:k\in\mathcal K_p,\ a\geq0]
\]
is a polynomial algebra over its displayed coefficient ring.
\end{lemma}
\begin{proof}
The coefficients for even $k$ lie in $R\otimes T_0$ by
\eqref{typical} and Lemma~\ref{Seven}. For every $k\ge2$ one has
\begin{equation}\label{typfrob}
 W[kp](X^p)=\prod_{\omega^p=1}W[k](\omega X).
\end{equation}
This follows by adding logarithms. On the right each coefficient is
a symmetric polynomial in all $p$th roots of unity with coefficients
in the ring generated by the coefficients of $W[k]$. The elementary
symmetric functions of the roots are integers, so the right hand side
requires no extension of the coefficient ring. Iteration reduces odd
indices to $\mathcal K_p$. The extra index $p$ is essential because
convergent single zetas start in weight two.

For each remaining series we can restrict to indices $p^a$. To see this
consider the Artin--Hasse exponential
\[
 \mathcal E_p(X)=\exp\left(\sum_{a\geq0} X^{p^a}/p^a\right)
    =\prod_{\substack{d\geq1\\ p\nmid d}}
                    (1-X^d)^{-\mu_{\rm ar}(d)/d}.
\]
The same argument as in \eqref{typical} proves the identity and
integrality of its coefficients over $R$. Successively divide $W[k]$
by $\mathcal E_p(z_a X^{p^a})$, where $z_a$ is the coefficient of
$X^{p^a}$ in the current remainder. Its logarithm has only $p$-power
degrees and this division kills the degree $p^a$ term. Thus the
factorization converges formally, and $z_a$ equals $Y_{k,a}$ plus a
polynomial over $R$ in the earlier $Y_{k,i}$. All coefficients of
$W[k]$ are therefore in the stated ring.

Every odd $m\ge3$ has a unique expression $m=kp^a$ with
$k\in\mathcal K_p$. In rational coordinates,
\[
 Y_{k,a}=\frac{\zeta(m)}{p^a}
       +\text{a polynomial in single zetas of smaller weights}.
\]
Triangularity and Theorem~\ref{th:ordcontent} give algebraic independence
over $\mathbb Q[t]$. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Sglobal}]
The divided power basis \eqref{Sdpbasis} follows by a triangular change
from Theorem~\ref{th:ordsym}. In weight $m$, $\eta_m$ and
$\zeta(m)/b(m)$ have the same coefficient on the new variable, so their
difference is an integral combination of divided monomials in smaller
weights and the Tate factor. Inverting by induction and using divided
power closure proves the claim.

At an odd prime write $m=kp^a$ as in Lemma~\ref{pgen}. Then
$v_p(b(m))=a$, including when $m$ is a power of $p$. The coefficient
of $Y_{k,a}$ in $\eta_m$ is $p^a/b(m)$, a unit. The remaining terms
are polynomials over the localized Tate subring in earlier variables,
by the polynomial presentation of $S_R$ and homogeneity. It follows
that $\eta_m$ can replace these generators simultaneously.

At two, $S_{(2)}$ already contains the full localized Tate ring by
Lemma~\ref{Seven}. For odd $k$, the term of degree $n$ in the odd part
of the exponentiated repetition formula belongs to $S_{(2)}$.
Indeed the exponential of the even part has coefficients in
$T_{(2)}$ by the estimate on $E_r$ in Theorem~\ref{th:ordrepeat},
and its reciprocal does too. The odd factor is the quotient. Its
degree $n$ coefficient is
\[
 \frac{\zeta(k)^n}{n!}+
 \sum_{\substack{\sum_{j\ {\rm odd}} j a_j=n\\a_1<n}}
      \prod_{j\ {\rm odd}}j^{-a_j}\frac{\zeta(kj)^{a_j}}{a_j!}.
\]
Every exponent in the sum is less than $n$. Induction on $n$ for
all odd $k$ at once gives every divided power of every odd single
zeta in $S_{(2)}$. As $b(k)$ is odd, Theorem~\ref{th:ordsym}
gives $S_{(2)}=S^{\mathrm{dp}}_{(2)}$.

Now \eqref{Sbasis} gives a local basis at every prime and consists of
rationally independent elements. In each weight both spans are finitely
generated subgroups of a common rational vector space, and equality
can be checked after localization at all primes. The quotient formula
follows by dividing corresponding lattice generators. The intersection
with $\mathbb Q[t]$ follows from rational independence.
\end{proof}

\begin{example}
In weight nine one can take $\eta_9=\zeta(3,3,3)$. The repetition
formula gives
\[
 \eta_9=\frac{\zeta(9)}3-\frac{\zeta(3)\zeta(6)}2+
                  \frac{\zeta(3)^3}{6}.
\]
In the projection killing all ordinary variables except $u_9$ this gives
$48u_9$. In the projection keeping only $u_3$ it gives the primitive
third divided power. These different projections explain why a valuation
computed from the single zeta term alone can be too large.
\end{example}

\subsection{Local contents and reduction of the symmetric subring}

The global basis allows one to test membership in $S$. We next measure
how its elements sit in the larger lattice $L$ at an odd prime.
The ring $S/pS$ and its image in $L/pL$ need not agree.
Fix $p$ odd and $k\in\mathcal K_p$. Define
\[
 \ell_j=v_p(c_{kp^j})-j,\qquad
 \delta_a=\min_{0\le j\le a}p^{a-j}\ell_j,\qquad
 Q_{k,n}=[X^n]W[k](X).
\]
The $\ell_j$ are nonnegative by Theorem~\ref{th:ordstretch}.
Extend $\nu_p$ to rational elements as in Theorem~\ref{th:ordcontent},
assigning $+\infty$ to zero.

\begin{theorem}\label{ghostcontent}
For $n=\sum n_a p^a$ in base $p$,
\[
 \nu_p(Q_{k,n})=\sum_a n_a\delta_a.
\]
More precisely,
\[
 \nu_p(Q_{k,n})=
 \min_{\sum p^j b_j=n}\sum_j b_j\ell_j .
\]
In particular a nonzero digit $n_a$ contributes valuation zero exactly
when $\ell_j=0$ for some $j\le a$.
\end{theorem}
\begin{proof}
Expanding $W[k]$ gives one term for each indicated partition, with
coordinates
\[
 \prod_j\left(\frac{c_{kp^j}}{p^j}\right)^{b_j}
       \prod_j\gamma_{b_j}(u_{kp^j}).
\]
The divided monomials are distinct, giving the minimum by
Theorem~\ref{th:ordcontent}. The least cost of a block of size $p^a$
is at most $p^{a-j}\ell_j$ by taking equal sized pieces. Conversely
$\delta_a\le p\delta_{a-1}$ and $\delta_a\le\ell_a$.
Replace costs by the $\delta$'s and carry groups of $p$ equal pieces
to the next level. The cost cannot increase and the final cost is
$\sum n_a\delta_a$. That value is attained by expanding each digit
piece independently using a minimizing $j$.
\end{proof}

\begin{theorem}\label{SymReduction}
Write $\bar S_p$ for the image of $S$ in $L/pL$. At two it is the
tensor product of the full Tate factor and the divided power factor
on $\zeta(3)$. At an odd prime put
\[
 a(k)=\inf\{j\ge0:v_p(c_{kp^j})=j\},\qquad \inf\varnothing=\infty .
\]
Then $\bar S_p$ is the tensor product over $\mathbb F_p$ of
\[
 \begin{cases}
 \mathbb F_p[t]/(t^p),&p=3,\\
 \mathbb F_p[t,w]/(t^{(p-1)/2},w^p),\quad w=t^{(p-1)/2}/p,&p\ge5
 \end{cases}
\]
and the factors
\[
 \mathbb F_p[\overline{Y}_{k,a}]/(\overline{Y}_{k,a}^{\,p}),
 \qquad k\in\mathcal K_p,\qquad a\ge a(k).
\]
Here $w$ is reduced only after formation in $L_{(p)}$.
The inclusion $\bar S_p\subseteq L/pL$ has a graded algebra retraction,
and $L/pL$ is free over $\bar S_p$.
\end{theorem}

\begin{proof}
At two Theorem~\ref{th:ordtwo} gives $d(m)>0$ for every odd $m>3$.
Consequently every positive divided power of such a $\zeta(m)$
vanishes modulo two, since it contains the factor $c_m^j$ at order $j$.
The assertion follows from the two-local description in the proof of
Theorem~\ref{Sglobal}.

At an odd prime the image of $T_0$ follows directly from
Lemma~\ref{Seven} and the Tate digit presentation.
Fix $k$ and write $b=a(k)$. If $a<b$, the image of $Y_{k,a}$ vanishes
by Theorem~\ref{ghostcontent}. For $b<\infty$, project the full ring
onto the divided power factor of $u_{kp^b}$. For $a\ge b$, $Y_{k,a}$
then maps to a unit times
$\gamma_{p^{a-b}}(u_{kp^b})$ by the defining series. These are
distinct digit generators. Projection onto the other selected ordinary
factors gives zero, since the sequences $kp^j$ for different starting
indices $k$ are disjoint. Consequently the indicated generators are
linearly independent in the indecomposable quotient of $L/pL$.
The same is true together with $t$ and, if present, $w$.

As in Theorem~\ref{th:orddigits}, extend these classes to a homogeneous
basis of the indecomposables and lift. The truncated polynomial
presentation is preserved because $t$ itself is retained and all the
other generators are truncated at $p$. Lemma~\ref{pgen} shows that the
indicated factors generate exactly the image in question. The other
factors are a complementary tensor factor, giving both assertions.
\end{proof}

The formula is effective in each bounded range. To decide the fate of
a generator in weight $kp^a$ one only needs to compute through that
weight, even when it is unknown whether $a(k)$ is finite.
For instance, for $p=3$ the tower beginning at $k=3$ has $a(3)=0$.
The generator in degree nine survives through the digit on $u_3$,
although its component on $u_9$ vanishes modulo three. The tower
beginning at $11$ has no generator surviving in weight eleven.
These checks use the exact entries of Proposition~\ref{prop:ordsmall}.

\subsection{Indices and dimensions}
Let $S^\mathrm{sat}=L\cap\mathbb Q S$. Define
\[
 P(u)=\frac{1}{1-u^2}\prod_{\substack{m\ge3\\ m\ {\rm odd}}}
                    \frac1{1-u^m},
 \qquad F_p(u)=\sum_{N\ge0}
 v_p([S^\mathrm{sat}_N:S_N])u^N.
\]
The coefficients of $P$ are the common ranks of the two rings,
indexed by weight.

\begin{corollary}
For each prime $p$ one has
\begin{align*}
 \frac{F_p(u)}{P(u)}
 ={}& (1-u^2)\sum_{n\ge0}v_p(H_n/J_n)u^{2n}\\
 &+\sum_{\substack{m\ge3\\ m\ {\rm odd}}}
 \left\{v_p(c_m/b(m))\frac{u^m}{1-u^m}
 +\mathbf1_{\{p\ne2\}}\sum_{j\ge1}
               \frac{u^{mp^j}}{1-u^{mp^j}}\right\}.
\end{align*}
The number of cyclic summands in the $p$-primary part of
$S^\mathrm{sat}_N/S_N$ is $[u^N]P(u)-\dim_{\mathbb F_p}(\bar S_p)_N$.
\end{corollary}
\begin{proof}
Multiply the indices through $S^{\mathrm{dp}}$ using the two
diagonal descriptions, which need not be diagonal in the same basis.
In a fixed odd coordinate the exponent sum contributes
$(1-X)\sum_{a\ge0}a X^a=X/(1-X)$, evaluated at $X=u^m$.
Legendre's formula gives
$(1-X)\sum_{a\ge0}v_p(a!)X^a=\sum_{j\ge1}X^{p^j}/(1-X^{p^j})$.
This proves the series identity. Saturation implies that the map
$S^\mathrm{sat}/pS^\mathrm{sat}\to L/pL$ is injective. Taking the
cokernel of the reduction of $S\to S^\mathrm{sat}$ now gives the
cyclic summand count by the structure theorem for finite abelian groups.
\end{proof}

\section{Hoffman indices and the integral Lie lattice}\label{hoffman}

The index of the Hoffman lattice is sensitive to two integral structures.
One is visible in the matrices of cuts on Hoffman words. The other is
the index of the Lie algebra generated by primitive depth-one lifts
inside the full lattice of infinitesimal associators. We give an
identity separating them. In particular the familiar factor $691$ in
weight twelve occurs in the Lie index and cancels out of the Hoffman
index in that weight.

The rational freeness question is the Deligne--Drinfeld conjecture.
For its recent proofs and the role of characteristic two see
\cite{OAIDD,Will,ES,Hirose}. Willwacher \cite[Theorem 1.3]{Will}
also gives free generators in the characteristic-two equation space.
Markarian \cite{Markarian} studies the underlying projection by means
of a double cover. Here we use the saturated lattice in characteristic
zero, keep track of its covolumes, and compute cuts in the
associator coordinates. The cancellation used below is Brown's
deconcatenation argument \cite[Theorem 6.1]{Brown} in these conventions.

\subsection{The cut matrices}
For odd $m\ge3$ fix $\sigma_m\in\Lambda_m$ with
$[x^{m-1}y]\sigma_m=-c_m$. Let $\mathcal H_{N,l}$ denote the set of
words in the two blocks $xy$ and $xxy$ of total letter length $N$
with exactly $l$ copies of $xxy$. These are the words underlying
the Hoffman values in \eqref{word}, in reversed index order. Use
unsigned coefficients for this section, which has no effect on
absolute determinants. The empty word is included.

Let $D_\sigma f$ be differentiation of
$f(T_{\exp_G(s\sigma)}B)$ at $s=0$. For the coefficient $f_w=[w]B$,
place a $y$ to the left of $w$ and an $x$ to the right as boundary
symbols. With $\sigma$ homogeneous of weight $m$,
\begin{equation}\label{cut}
 D_\sigma f_w=\sum_{w=u v z,\ |v|=m}
  \big(\mathbf1_{\{\mathrm{right}=x\}}-
       \mathbf1_{\{\mathrm{left}=x\}}\big)[v]\sigma\, f_{u z}.
\end{equation}
Here left and right denote the letters just outside $v$.
The two terms come from substitution of $[\sigma,x]$ for an $x$,
and the artificial $x$ on the right records right multiplication
by $\sigma$.

In an augmented Hoffman word there are no $yy$ or $xxx$ sequences.
The only repeated edges are the $l$ occurrences of $xx$. At a
nonzero cut the outside letters differ. In the $m+1$ edges from
one to the other there must be an odd number of repeated edges
because $m$ is odd. Deleting the segment leaves a Hoffman word:
at the junction the letters differ, and the boundary conditions
are preserved. Its number of repeated edges has fallen by an odd
positive integer.

Define $M_{N,l}$ for $l>0$ with rows $w\in\mathcal H_{N,l}$
and columns $(m,w')$ for $m$ odd at least three and
$w'\in\mathcal H_{N-m,l-1}$. Enter the coefficient of $f_{w'}$
in \eqref{cut} for $\sigma=\sigma_m$. Retain only cuts which decrease
$l$ by one. The matrix is square because the unique initial segment
$(xy)^a xxy$ determines $m=2a+3$ and leaves such a word $w'$.

\begin{lemma}\label{cutlemma}
The matrices $M_{N,l}$ are independent of the choice of $\sigma_m$
subject to the specified coefficient. They have odd determinant.
\end{lemma}
\begin{proof}
Only three types of interior word occur in the cuts under consideration.
For $m=2r+1$ put
\begin{equation}\label{cutK}
 K(A,B)=2c_m\left\{\binom{2r}{2B+2}
      -(1-2^{-2r})\binom{2r}{2A+1}\right\},
 \qquad A+B=r-1.
\end{equation}
For $v=(xy)^A xxy(xy)^B$, the coefficient $[v]\sigma_m$ is
$K(A,B)$. Apply the formula in the proof of Theorem~\ref{th:ordtwo}
with $a=B,b=A$ to the infinitesimal point $\exp_G(s\sigma_m)$
at parameter zero. Only the $j=r$ term survives to first order.
The sign $(-1)^r$ in \eqref{word} cancels its mate in that formula.
For the reversed word the same coefficient applies, since reversal
on a Lie word of degree $m$ acts by $(-1)^{m-1}$, by induction on
brackets. If the repeated edge meets an outside letter, the interior
word is $(xy)^r x$. Its coefficient is
\[
   -2\sum_{A+B=r-1}K(A,B),
\]
by shuffling $x$ into $(xy)^r$ and pairing against the primitive
$\sigma_m$. Each insertion adjacent to an existing $x$ is counted
twice, and insertion at the end is counted once. This proves the
three rules and the asserted independence.

By \eqref{cutK}, $K(A,B)-K(B,A)$ is even, since the binomials with
odd lower indices agree. Theorem~\ref{th:ordtwo} shows that
$K(r-1,0)$ is odd. Consider an interior cut of the first type
which does not begin at the first letter of $w$. Its preceding
letter is $y$ and the letter before that is $x$. Shift the interval
one letter to the left. Its new interior is the reversal of
$(xy)^B xxy(xy)^A$, its sign reverses and its deletion leaves
the same word. Conversely a reversed-type cut shifts one place to
the right to recover the first type. Its right neighbour is $y$,
so this shift is possible even at the last block using the artificial
right $x$. The paired contributions cancel modulo two, and the
boundary-edge type is even already.

Only initial segments $(xy)^A xxy(xy)^B$ remain modulo two.
Order rows by the initial run length $A$ of blocks $xy$, and
columns by $(m-3)/2=A+B$. At equality $B=0$ and the remaining
word determines the row uniquely. Ordering within each diagonal
block by that remaining word gives a triangular matrix with diagonal
ones modulo two.
\end{proof}

\subsection{An index identity}
Let $\mathfrak f$ be the integral Lie subalgebra of $\Lambda$
generated by the $\sigma_m$. Write
\[
 i_N=[L_N:\langle f_w:w\in\bigcup_l\mathcal H_{N,l}\rangle_{\mathbb Z}],
 \qquad j_m=[\Lambda_m:\mathfrak f_m].
\]
Use $1$ for a zero-rank index. Put
\[
 W_d=[u^d]\frac{1-u^2}{1-u^2-u^3},\qquad W_d=0\text{ for }d<0.
\]
This counts ordered words of odd weights at least three, since
$\sum_{m\ge3,\ m\ {\rm odd}}u^m=u^3/(1-u^2)$.
Define integers $D_{N,l}$ by setting $D_{N,l}=1$ for empty word
sets, and otherwise by
\begin{align}
 D_{2n,0}&=\frac{6^nH_n}{(2n+1)!},\label{cut0}\\
 D_{N,l}&=|\det M_{N,l}|
         \prod_{\substack{3\le m\le N\\ m\ {\rm odd}}}
                D_{N-m,l-1}\qquad(l>0).\label{cutrec}
\end{align}

\begin{theorem}\label{indexid}
The Lie algebra $\mathfrak f$ is free on the specified generators
and each $j_m$ is finite and odd. These indices are independent
of the chosen primitive lifts. Define
\[
  A_d=\prod_{m=3}^{d}j_m^{\,\sum_{a\ge1}W_{d-am}} .
\]
Then
\begin{equation}\label{detid}
 \prod_{l\ge0}D_{N,l}=
       i_N\prod_{0\le n\le N/2} A_{N-2n}.
\end{equation}
In particular $\Lambda\otimes\mathbb Z_{(2)}$ is freely generated
as a Lie algebra by any such set of lifts.
\end{theorem}

\begin{proof}
The dual basis of $L_N$ from Theorem~\ref{torsor} consists of a
Tate coefficient functional extracting the coefficient of $t^n/H_n$
and an ordered enveloping monomial of total remaining weight.
Form instead the pairing matrix of the Hoffman words with the
functionals which use \emph{all associative words} in the $\sigma_m$
in that remaining weight. This matrix is square. For fixed length $l$
of an associative word the number of pairs
$(n,(m_1,\ldots,m_l))$ with $2n+\sum m_i=N$ is
$|\mathcal H_{N,l}|$, by successive removal of segments $(xy)^a xxy$.

The pairing is evaluated by applying \eqref{cut} successively in
word order, then evaluating on the even section and extracting the
Tate coefficient. Indeed the group action evaluates on an ordered
product of exponentials by inserting the leftmost factor last in
the action, so its derivative is applied first to the function.
Each differentiation lowers the number of threes by at least one.
The matrix is block triangular for this number versus the word length.
On a diagonal block all cuts lower it by exactly one. Factoring
off the first cut gives the matrix $M_{N,l}$ followed by the
block diagonal sum of the smaller pairing matrices indexed by $m$.
At level zero the entry has absolute value \eqref{cut0} by the
formula for $V_n$. This proves that the absolute determinant of
the full pairing is the left hand side of \eqref{detid}.

The determinant is odd by Lemma~\ref{cutlemma} and the valuation
of $V_n$ at two. In particular the associative words are independent
over $\mathbb Q$ and span the rational enveloping algebra in each
degree. Independence gives injectivity of the map from the free
associative algebra, hence of the map from the free Lie algebra.
Rational spanning of the Lie algebra follows by the
Poincar\'e--Birkhoff--Witt basis theorem: a basis of a proper rational
Lie subalgebra extended to a full basis would leave missing
enveloping monomials. All $j_m$ are therefore finite.
Another choice of primitive lift in degree $m$ differs by a rational
combination of brackets of lower weights. In fact brackets have zero
one-$y$ component by the additive depth-one formula, and the free
Lie description leaves precisely one generator in this odd weight.
The resulting change in the rational Lyndon bracket basis has
determinant one, by ordering by bracket length. This proves
independence of the indices.

The index of $U_{\mathbb Z}(\mathfrak f)_d$ in
$U_{\mathbb Z}(\Lambda)_d$ equals $A_d$. To see this take Smith
bases of the homogeneous inclusions and order the corresponding
enveloping monomials identically. A given Smith entry of weight $m$
occurs to total exponent $\sum_{a\ge1} W_{d-am}$, since monomials
containing the corresponding letter at least $a$ times are in
bijection with all ordered basis monomials in weight $d-am$.
The theorem on ordered bases over $\mathbb Z$ here follows by the
same reordering and rational independence as in
Theorem~\ref{torsor}. The free associative words in the generators
are an integral basis of the smaller enveloping algebra.
The absolute determinant of the pairing of two sublattices in
perfect duality is the product of their respective indices.
This proves \eqref{detid}. Taking $N=m$ shows $j_m$ is odd,
and localization proves the last assertion.
\end{proof}

\begin{corollary}
Over $\mathbb Z_{(2)}$ the Hopf algebra $B_G$ is the shuffle
Hopf algebra on one letter of each odd weight at least three,
with deconcatenation coproduct. The comparison preserves the full
weight grading.
\end{corollary}
\begin{proof}
Take the graded dual of the free associative algebra with the letters
primitive, using Theorems~\ref{torsor} and~\ref{indexid}. Expanding
the coproduct assigns each letter to one of the two factors in its
original order. The dual multiplication is exactly shuffle.
\end{proof}

The integral shuffle description at two depends on the primitive
normalization. For example the letter of weight seven pairs to $16$
up to sign with the unnormalized single zeta, even though the integral
Lie algebra has a free generator in that weight after localization.

\subsection{Exact low-weight indices}\label{lowindices}

\begin{proposition}\label{idxexample}
For $3\le m\le16$ the Lie indices $j_m$ are one except for
\[
 j_{12}=691,\qquad j_{15}=691,\qquad j_{16}=3617.
\]
The first Hoffman indices are
\[
\begin{array}{c|rrrrr}
 N& 0,1,2,3&4&5&6&7\\ \hline
 i_N&1&3&5&9&453
\end{array}
\qquad
\begin{array}{c|r}
 N&i_N\\ \hline
 8 & 4\,125\\
 9 & 1\,182\,195\\
 10& 8\,876\,016\,315\\
 11& 1\,882\,511\,055\,376\,875\\
 12& 85\,539\,786\,383\,099\,129\,878\,125
\end{array}
\]
\end{proposition}

The primes in weights twelve and sixteen occur in the classical
congruences for the Ihara bracket. See Schneps
\cite[Introduction, (0.1)--(0.2)]{Schneps} for both relations
and the distinction between a depth cancellation and a coefficient
congruence. Here we compute the full integral indices. We give the
matrix construction and intermediate determinants so that one can
check both the saturation and the normalization of the brackets.

\begin{proof}
For $m=3,5,7,9,11,13$ use the matrices $M$ of
Proposition~\ref{prop:ordsmall}, with the same free column order.
Take the $\sigma_m$ to have column of coordinates $-c_m M e_1$,
where $e_1$ is the first unit vector. They are integral by the
denominator calculation there. These are all the lifts needed
for nontrivial brackets up to weight sixteen.
For words in the ordered alphabet $3<5<7<\cdots$ use the Lyndon
bracket with longest proper Lyndon suffix, writing $[w]_{\sigma}$
for its value on the chosen lifts. Use the bracket operation
\[
 [a,b]_* = D_a b + ba - D_b a - ab,\qquad
 D_a x=[a,x],\qquad D_a y=0,
\]
obtained by comparing the mixed terms in the two products.
Here $D_a$ on word polynomials denotes the substitution derivation
of Lemma~\ref{section}. Explicitly in each monomial of $b$, replace
one $x$ at a time by $ax-xa$ and sum over positions.

Form a matrix whose rows are these bracket polynomials for the
Lyndon words of length at least two and weight $m$, expanded in
all $2^m$ binary words as columns. In even degree its rational
row space is all of $\mathfrak g_m$. In odd degree its rational
row space is the kernel of the depth-one functional, by
Theorem~\ref{indexid}. The chosen lift splits off a generator of the
image of this functional on the integral lattice. Thus in either
case the index of the row lattice in its saturation in the word
lattice equals $j_m$. This avoids choosing a lift of weight fifteen.
The upper triangular column Hermite form, with zero columns suppressed,
has determinant of absolute value this index by Smith reduction.

Here are the rows to use and the first row of the resulting Hermite
form. Every other row of that form is the corresponding unit row.
Each tuple in the middle column denotes a single Lyndon word.
\[
\begin{array}{c|l|l}
m&\text{Lyndon words}&\text{first row}\\ \hline
8 &(3,5)&1\\
10&(3,7)&1\\
11&(3,3,5)&1\\
12&(3,9)\,(5,7)&691,\ 359\\
13&(3,3,7)\,(3,5,5)&1,\ 0\\
14&(3,3,3,5)\,(3,11)\,(5,9)&1,\ 0,\ 0\\
15&(3,3,9)\,(3,5,7)\,(3,7,5)&691,\ 359,\ 0\\
16&(3,3,3,7)\,(3,3,5,5)\,(3,13)
  \,(5,11)\,(7,9)
    &3617,\ 1601,\ 2645,\ 3402,\ 53
\end{array}
\]
In the other weights through sixteen there are no such rows.
For example in degree twelve the two columns $(691,0)^{\mathsf T}$
and $(359,1)^{\mathsf T}$ give the congruence of the first
bracket with $359$ times the second. Doubling gives the usual
coefficient $27$ modulo $691$.

For the remaining computation form \eqref{cut} with the three
coefficient rules of Lemma~\ref{cutlemma} and use \eqref{cutrec}.
The nontrivial diagonal factors for $4\le N\le12$ are given below,
with a dash for an empty level. Unlisted higher levels, when present,
contribute one.
\[
\begin{array}{c|r r r r}
 N&D_{N,0}&D_{N,1}&D_{N,2}&D_{N,3}\\ \hline
 4&3&-&-&-\\
 5&-&5&-&-\\
 6&9&-&1&-\\
 7&-&453&-&-\\
 8&15&-&275&-\\
 9&-&1182195&-&1\\
 10&9&-&986224035&-\\
 11&-&27940794885&-&67375\\
 12&945&-&62548140096001585974375&-
\end{array}
\]
For $N<12$ the product of the $A_d$ in \eqref{detid} is one.
At $N=12$ it is $691$. This gives the stated indices.
\end{proof}

\subsection{Invariant factors by a second reduction}

The determinant computes the order of the Hoffman quotient. Its
exponent is a different arithmetic invariant. It is the smallest
positive integer that clears the Hoffman denominators of every
admissible word in that weight. We can recover both at once in
small weights by a computation that does not use cut matrices or
the infinitesimal pentagon.

\begin{proposition}\label{smithH}
The following table lists the invariant factors greater than one
of the Hoffman quotient, in divisibility order. The middle columns
give the number of Hoffman words and the rank of the relation
matrix used below.
\[
\begin{array}{r|r|r|l}
 N & \#\mathcal H_N & \text{rank} & \text{invariant factors}\\
 \hline
 3&1&1&\text{none}\\
 4&1&3&3\\
 5&2&6&5\\
 6&2&14&9\\
 7&3&29&453\\
 8&4&60&4125\\
 9&5&123&3,\ 9,\ 43785\\
 10&7&249&3,\ 2958672105\\
 11&9&503&3,\ 3,\ 3,\ 45,\ 1549391815125
\end{array}
\]
Here $\mathcal H_N=\bigcup_l\mathcal H_{N,l}$.
\end{proposition}
\begin{proof}
Take the $2^{N-2}$ words $x\{x,y\}^{N-2}y$ as columns, in the
sign convention of \eqref{word}. Include the relations identifying
a word with the reverse word with letters exchanged. These follow
from duality and the shuffle antipode, since the numbers of $y$'s
in the two words sum to $N$.

Use the regularized double shuffle relations of
\cite{IKZ,FurDS}. For each $1\le a\le\lfloor N/2\rfloor$ take all
admissible pairs $u,v$ of lengths $a,N-a$ with $u=y$ if $a=1$.
Include the relation
\[
 (u\mathbin{\mathord{\amalg}}v)-u*v,
\]
where the first product is the sum of all binary interleavings with
multiplicity, and the second interleaves the blocks $x^{i-1}y$,
also allowing a pair of blocks from opposite words to merge by
addition of their indices. For clarity, $\mathbin{\mathord{\amalg}}$ here
denotes the ordinary word shuffle. The latter product can be read
in reverse order because simultaneous reversal of both input lists
reverses the output lists with the same multiplicities. When $u=y$
the unique leading $y$ term cancels. In the series regularization of
\cite[(1.4)--(1.5)]{FurDS} the correcting factor starts with two
consecutive copies of the index-one letter, so no correction enters
the comparison with just one leading $y$. Thus these rows hold for
every associator.

Here are precise elimination instructions to reproduce the table.
Put Hoffman columns first and use lexicographic order $x<y$ within
each of the two groups. For each row, while it is nonzero, take its
last nonzero position $i$. If there is a stored row at $i$, subtract
the multiple killing this position. Otherwise store the current
row there and advance to the next input row. One can stop as soon as
all non-Hoffman positions have rows, since rational independence
precludes further pivots. In each displayed weight all such positions
are reached, giving the ranks in the table. Assign the Hoffman
columns the successive coordinate vectors of $\mathbb Q^{\#\mathcal H_N}$.
Going from left to right assign each remaining column $i$ the vector
\[
 M_i=-\sum_{k<i}(R_{ik}/R_{ii})M_k,
\]
where $R_i$ is its stored row. This uses rational relations in a
torsion-free lattice and so does not require an integral completeness
theorem for double shuffle.

Let $b$ be the least common multiple of the reduced denominators of
these vectors. Compute a square column Hermite basis $H$ for the
span of all the columns $b M_i$. Then $H/b$ is a basis for the
full lattice in Hoffman coordinates by Lemma~\ref{shuffle}.
The matrix $bH^{-1}$ is integral because the Hoffman columns were
included. Taking its Smith form and omitting units gives the last
column of the table. The last factor in each nontrivial row must
equal $b$, and the product agrees with $i_N$ from \eqref{detid}.
\end{proof}

For example, the weight-nine quotient has a three-primary part
requiring three generators. Its exponent at three is $9$, while
its order at three is $243$. In weight ten the three-primary part
requires just two generators, despite the increase in the order of
the full quotient. The invariant factors also give the exact rank of
the Hoffman span after reduction modulo any prime. Subtract from
$\#\mathcal H_N$ the number of displayed factors divisible by that
prime.

\subsection{Propagation of a bracket congruence}\label{propagate}

We next quantify the effect of a single congruence in all higher
weights. Use the free associative words on the odd letters. The
following argument treats both primes above, and permits the
relation to contain longer Lie brackets of the same weight.

\begin{theorem}\label{propagation}
For $(d,p)=(12,691)$ or $(16,3617)$ and every $m$ one has
\begin{equation}\label{propbound}
 v_p(j_m)\ \ge\
       \sum_{e\mid m}\mu_{\rm ar}(e)\,W_{m/e-d}\qquad (m\ge1).
\end{equation}
Here $j_1=j_2=1$. With the lifts of
Proposition~\ref{idxexample} and arbitrary subsequent primitive lifts,
$\Lambda_{qd+3}/\mathfrak f_{qd+3}$ contains an element of order
$p^q$ for every $q\ge1$.
\end{theorem}

\begin{proof}
Work over $R=\mathbb Z_{(p)}$. With the list of Lyndon brackets in
degree $d$ as above, take the first bracket minus the combination
of the remaining brackets with coefficients given by the first row
of the Hermite form after its first entry. Denote the resulting
free Lie polynomial by $P$. The column lattice calculation shows
that its value on the lifts is divisible coefficientwise by $p$.
Thus $\tau=P(\sigma)/p$ belongs to $\Lambda_d$.

Order ordinary associative words of a fixed weight by length,
shorter first, and then lexicographically. The first word of
$P$ is $ab$ with $a=3$ and $b=d-3$. Its coefficient is a unit:
it is $1$ in degree twelve and $-2645$ in degree sixteen.
In particular $a\ne b$. In the following count we write the
ordinary letters for their images $\sigma_m$.

Let $\mathfrak f'$ be the $R$-Lie algebra generated in $R\otimes\Lambda$
by $R\otimes\mathfrak f$ and $\tau$. Its enveloping algebra is the
associative subalgebra generated by these letters in the rational
enveloping algebra. Indeed each graded Lie piece is free over $R$,
and the ordered monomials are independent over the fraction field.
A basis of this enlarged associative algebra consists of words on the
old letters and $\tau$ in which the adjacent ordinary letters $ab$
do not occur. For spanning, solve $P=p\tau$ for $ab$. The other
ordinary words in this substitution occur later in the indicated
order. To check termination, first compare the words after replacing
every $\tau$ by $ab$. In case of equality the number of $\tau$'s has
increased. At fixed weight there are only finitely many possibilities.

For independence, expand $\tau$ as $P/p$. The leading ordinary word
comes from replacing each $\tau$ by $ab$. These leading words are
distinct and exhaust all ordinary words. In fact occurrences of $ab$
cannot overlap because $a\ne b$, and no occurrence can cross the
boundary of an expanded $\tau$. Hence marking all occurrences in an
ordinary word recovers exactly one of the proposed basis words.
The leading coefficient for a word with $q$ marks is a unit times
$p^{-q}$. It follows from the triangular determinant that the
valuation of the index of the old enveloping algebra in the new one,
in weight $n$, is the number of occurrences counted over all ordinary
words of that weight. Marking a single occurrence leaves an arbitrary
prefix and suffix. With $W(u)=\sum W_n u^n$ this count has series
$u^d W(u)^2$.

Put $b_m'=v_p([\mathfrak f'_m:R\otimes\mathfrak f_m])$.
The ordered-basis index computation in Theorem~\ref{indexid} gives
a second expression for the same series. Thus
\[
 W(u)\sum_{m\ge1}\frac{b'_m u^m}{1-u^m}=u^d W(u)^2,
 \qquad
 \sum_{m\mid n} b'_m=W_{n-d}.
\]
M\"obius inversion proves \eqref{propbound}, since $\mathfrak f'$
is contained in $R\otimes\Lambda$.

Finally consider $(\operatorname{ad}\tau)^q\sigma_3$ in the integral
Lie algebra. Its multiple by $p^q$ belongs to $\mathfrak f$.
The free associative expansion of
$(\operatorname{ad}P)^q a$ has a unit coefficient on the word
$a(ab)^q$. Indeed in the expansion $\sum_{i=0}^q
(-1)^{q-i}\binom qi P^i a P^{q-i}$ only $i=0$ can contribute,
as no length-two term of $P$ starts with $aa$, and the other
terms have greater length. Thus the numerator is not divisible
by $p$ even in the free associative algebra. The class of the
original element has order exactly $p^q$.
\end{proof}

For the first pair, \eqref{propbound} already gives
$v_{691}(j_m)\ge W_{m-12}$ for $12\le m<24$.
The lower bounds concern the normalized integral Lie words inside the
saturated Lie lattice. No comparison of the integral Galois image
with that lattice is involved.

\subsection{Explicit Hoffman coordinates at two}

We can also use the cut argument to remove all basis choices from
the two-local divided power presentation. Give the alphabet of odd
weights at least three the order
\[
     \cdots <9<7<5<3 .
\]
Only finite subalphabets occur at bounded weight. For a word
$\lambda=(m_1,\ldots,m_l)$ put $a_i=(m_i-3)/2$ and define
\[
   h_\lambda=\zeta(3,\{2\}^{a_l},3,\{2\}^{a_{l-1}},\ldots,
                              3,\{2\}^{a_1}).
\]
In word order this is the coefficient for
$(xy)^{a_1}xxy\cdots(xy)^{a_l}xxy$, up to the depth sign. Here
Lyndon means strictly smaller than each nonempty proper suffix
for the displayed alphabet order.

\begin{theorem}\label{LyndonHoffman}
For $R=\mathbb Z_{(2)}$ there is an isomorphism of graded algebras
\[
 R\otimes L=\Gamma_R\bigl(t,h_\lambda:
                       \lambda\text{ a nonempty Lyndon word}\bigr).
\]
In particular the normalized divided monomials in this specified set
of individual Hoffman values form an $R$-basis.
\end{theorem}
\begin{proof}
Use the shuffle presentation following Theorem~\ref{indexid} and the
even section. The basis of $R\otimes L$ is then indexed by a Tate
divided power and a word in odd letters. Filter by length in the odd
letters, with the Tate factor of length zero. By \eqref{cut}, $h_\lambda$
has length at most $l$. In the part of length $l$ modulo two, every
cut is a prefix deletion as in Lemma~\ref{cutlemma}. The first
cut uses the segment $(xy)^{a_1}xxy$ and possibly some of the
following $xy$ blocks. If any extra blocks are taken, the first
letter of the resulting odd word increases numerically, hence
decreases in the specified order. If none are taken the coefficient
is one modulo two and one applies the same argument to the rest.
No $xy$ blocks remain after all the threes have been removed,
since the original last block was $xxy$. Thus the top length part
has greatest lexicographic word $\lambda$ with coefficient one
and no Tate factor.

We recall the integral triangularity used for the shuffle product.
Factor each odd word uniquely as a nonincreasing concatenation of
Lyndon words. The greatest word in the shuffle product of those
factors is their concatenation, with coefficient the product of the
factorials of the multiplicities \cite[Chapter 6]{Reut}. Division by
these factorials is integral by the free action on labelled shuffles.
Replacing a factor by a strictly smaller word of the same length
can only give smaller output words for the corresponding interleavings.
These considerations apply also when the factors are sums. More
explicitly the multinomial formula expands divided powers into
products of the divided powers of each summand. A summand divisible
by two contributes zero modulo two whenever it is used, since
$\gamma_j(2f)=2^j\gamma_j(f)$ and the positive-weight divided
powers are integral.

It follows that the products of divided powers of $h_\lambda$ give
a triangular matrix with diagonal ones modulo two, first by odd
length and then by lexicographic order at top length. Multiplying
once by the prescribed Tate divided power gives the desired Tate
index unchanged at top length. Every basis pair occurs exactly once
by Lyndon factorization. In each finite weight the determinant is a
unit in $R$, proving the theorem.
\end{proof}

For example the first letter pair forming a Lyndon word in the
specified order is $(5,3)$. It supplies $\zeta(3,3,2)$ in weight
eight in addition to products and divided powers of lower-weight
variables. Reversing the alphabet was necessary for the chosen cut
triangularity because taking an extra $xy$ block makes the leading numerical
weight larger. The one-letter cases recover the simultaneous
coordinates in Theorem~\ref{th:ordtwo}.

\section{Normalization and almost integral elements}\label{sec:norm}

We now forget the grading and ask which rational functions can be adjoined integrally. The answer distinguishes three rings, even on a single divided power variable. Write $C^*$ for the complete integral closure of a domain $C$ in its fraction field, that is, the set of $f$ for which some $0\ne g\in C$ satisfies $gf^j\in C$ for every $j\ge0$. The possibility that $(C^*)^*$ strictly contains $C^*$ is classical \cite{Heinzer}. In the present example the discrepancy admits a description one monomial at a time.

Use $C=T\otimes\Gamma_{\mathbb Z}(Z_i)$ from the integral calculation and $P=\mathbb Q[t,Z_i]$. Put
\[
 h_p=\begin{cases}p,&p=2,3,\\(p-1)/2,&p\ge5,\end{cases}
 \qquad
 \lambda_p(n,a)=\frac{p n}{h_p(p-1)}+\frac{\sum_i a_i}{p-1}.
\]
For a term $c\,t^nZ^a$ with $c\ne0$ set $w_p=v_p(c)+\lambda_p(n,a)$. Let $C_{\ge}$ consist of polynomials in $P$ whose terms have $w_p\ge0$ for all $p$. In $C_>$ require in addition $w_p>0$ for each nonconstant term and each prime. Both are rings by additivity on products of terms.

\begin{theorem}\label{th:norm}
In the common fraction field one has
\[
 C\subsetneq\overline C=C^*=C_>
       \subsetneq(C^*)^*=C_{\ge}=(C_{\ge})^*,
\]
where $\overline C$ is the integral closure. The conductor of $C$ in $\overline C$ is zero. The inclusion $C\to\overline C$ induces a bijection of prime spectra and isomorphisms of all corresponding residue fields.
\end{theorem}

\begin{proof}
Write $s_p$ for the sum of base $p$ digits. If $n=h_p q+r$ with $0\le r<h_p$, the loss between the linear estimate and the exact denominator is
\begin{equation}\label{eq:defect}
 \lambda_p(n,a)-v_p\left(H_n\prod_i a_i!\right)
 =\frac{p r/h_p+s_p(q)+\sum_i s_p(a_i)}{p-1}
 =:\delta_p(n,a).
\end{equation}
This follows from $v_p(H_n)=q+v_p(q!)$ and Legendre's formula. Thus membership in $C$ is exactly the system $w_p\ge\delta_p$ on all terms. The defect is strictly positive away from constants.

Each nonconstant monomial of $C_>$, including its coefficient, has all sufficiently high powers in $C$. At primes dividing the denominator of the coefficient, its positive $w_p$ grows linearly under taking powers, while the defect is at most logarithmic in the exponent by \eqref{eq:defect}. At all other primes no condition needs to be checked beyond integrality of the coefficient. The constant term is an integer. Consequently $C_>\subset\overline C\subset C^*$, using closure of integral elements under sums and the common denominator of a finite module in the fraction field.

An almost integral element over any of the rings under discussion belongs to $P$. Indeed $P$ is a unique factorization domain, since factorization in finitely many variables is preserved by adjoining more variables. A nonconstant irreducible factor in a reduced denominator cannot be cancelled in every power by a fixed multiplier. Extend $w_p$ to nonzero polynomials by taking the minimum over terms. This is multiplicative in additive notation. To see this, fix a lexicographic ordering of the finitely many variables in a product, and among terms attaining the minimum take the lexicographically greatest exponent in each factor. Their sum is reached by only one pair of minimum terms. Contributions of greater value at the same exponent cannot cancel the leading coefficient modulo its next power of $p$. In particular $(C_{\ge})^*=C_{\ge}$, since a negative minimum would make the value of the product with a fixed multiplier eventually negative.

Suppose now $gf^j\in C$ for all $j$, with $g\ne0$ in $C$. If $f\in C_{\ge}$ has a nonconstant term of value zero at $p$, take the greatest exponent $A=(n,a)$ among its terms of value zero and the greatest $B=(m,b)$ among the minimum terms of $g$. Then $A\ne0$. By the product argument, $gf^j$ has a term at $B+jA$ of fixed value $w_p(g)$. Its defect is unbounded as $j$ varies. Indeed take
\[
 j=h_p\sum_{\ell=1}^k p^{L\ell}
\]
with $L$ fixed and large. If $n>0$, the quotient on division of $m+jn$ by $h_p$ consists of the digits of $\lfloor m/h_p\rfloor$ and $k$ disjoint copies of the digits of $n$. If $n=0$, use a positive $a_i$ instead, so $b_i+ja_i$ contains $k$ disjoint copies of the digits of $h_p a_i$. In either case the digit sum grows at least as fast as $k$, contradicting \eqref{eq:defect}. This proves $C^*=C_>$.

For $f\in C_{\ge}$, let $g$ be the product of the primes in the denominators of its coefficients, with empty product one. Then $gf^j\in C_>$ for every $j$. At the selected primes all terms acquire strictly positive value and elsewhere the coefficients are locally integral. Thus $(C_>)^*=C_{\ge}$.

For strictness, take one ordinary divided power variable $Z$. The element $Z/2$ belongs to $C_{\ge}$ and has value zero at two. For every $n\ge1$, $Z^n/2^{n-1}$ belongs to $C_>$, and belongs to $C$ only when $s_2(n)=1$. Moreover if a nonzero $g\in C$ has a term with $Z$-exponent $b$, multiplying by $Z^n/2^{n-1}$ adds exactly one to the value of that term at two. Taking $n$ with many binary digits equal to one above all digits of $b$ makes the resulting defect arbitrarily large. This proves the conductor assertion.

Finally let $\mathfrak p$ be a prime of $C$. If it meets no nonzero integer, inverting the integers identifies both rings with $P$. Otherwise $\mathfrak p$ contains a prime integer $p$. Every nonconstant term of $C_>$ has some power in $pC$, by the same growth estimate with one extra unit of valuation required at $p$. Hence every prime above $p$ contains all these terms, and the unique prime above $p$ is the kernel of the constant coefficient modulo $p$, with residue field $\mathbb F_p$. This applies to both rings and finishes the proof.
\end{proof}

For instance, in the motivic ring one can take $Z$ of weight three. Then $Z^3/4$ is missing from the lattice but its square and cube both belong to the lattice. The normalization detects a failure of seminormality already in one variable. The second enlargement has a different source, namely the possibility of zero value at an individual prime.

\end{document}